\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,footskip=24pt]{geometry}
\usepackage{booktabs,array,needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{patterns,shapes.geometric,arrows.meta,calc}
\usepackage[colorlinks,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}[theorem]
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newtheorem*{remark*}{Remark}

\hypersetup{
  pdftitle={The Kolountzakis-Lev (2021) level-zero uniform-density problem has a negative answer},
  pdfauthor={Dave Goel}
}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Sc}{\mathcal{S}}
\newcommand{\ABeur}{\mathcal{A}_{\mathrm{Beur}}}
\newcommand{\Asym}{\mathcal{A}_{\mathrm{sym}}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\one}{\mathbf{1}}

\title[The Kolountzakis--Lev (2021) level-zero uniform-density problem]{The Kolountzakis--Lev (2021) level-zero uniform-density problem has a negative answer}
\author{Dave Goel}
\date{}
\dedicatory{\upshape\small \href{https://doi.org/10.5281/zenodo.24915695}{December 6, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/LLJFW.CEJAE}{mathpreprints.org/LLJFW.CEJAE}}

\usepackage{enumitem}
\usepackage{xurl}
\begin{document}

\begin{abstract}
We answer the level-zero uniform-density problem of Kolountzakis and Lev (2021) in the negative.
Whereas every bounded-density translational tiling of the real line at a nonzero level forces uniform density, uniform density fails completely at level zero, even for uniformly discrete sets and real even Schwartz tiles.
In fact, arbitrary prescribed closed intervals are realized simultaneously as Beurling and nested symmetric density spectra across every spectral gap avoiding half-integer aliasing, yielding an elementary proof of Lev's theorem on level-zero-only sets.
Beyond the disproof, we establish the sharp universal spectral-gap lower density bound with single-lattice rigidity for gaps adjacent to the origin, pinpoint exponential decay as the exact threshold on the stretched-exponential scale between forced uniform density and failure, and construct parallelogram-free (Sidon) irreducible tilings in every higher dimension.\footnotemark[2]
\end{abstract}

\maketitle
\thispagestyle{empty}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-07, 05:00 UTC} --- v1.21: \href{https://doi.org/10.5281/zenodo.24915695}{doi:10.5281/zenodo.24915695} (latest \href{https://doi.org/10.5281/zenodo.24915694}{24915694}) $\cdot$ \href{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v1.21}{GitHub v1.21} $\cdot$ \href{https://hexagonmath.org/2612.00652}{Hexagon 2612.00652}
\item \textbf{2026-12-07, 05:52 UTC} --- v1.22: \href{https://doi.org/10.5281/zenodo.24916932}{doi:10.5281/zenodo.24916932} $\cdot$ \href{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v1.22}{GitHub v1.22}
\item \textbf{2026-12-07, 17:40 UTC} --- v1.32: \href{https://doi.org/10.5281/zenodo.24946658}{doi:10.5281/zenodo.24946658} $\cdot$ \href{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v1.32}{GitHub v1.32}
\item \textbf{2026-12-08, 11:01 UTC} --- v2.01: \href{https://doi.org/10.5281/zenodo.24971433}{doi:10.5281/zenodo.24971433} $\cdot$ \href{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v2.01}{GitHub v2.01}
\item \textbf{2026-12-20, 18:43 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25459316}{doi:10.5281/zenodo.25459316} $\cdot$ \href{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v3}{GitHub v3}
\item \textbf{2026-12-22, 17:03 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25535996}{doi:10.5281/zenodo.25535996} $\cdot$ \href{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v4}{GitHub v4}
\item \textbf{2026-12-23, 02:33 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25549397}{doi:10.5281/zenodo.25549397} $\cdot$ \href{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v5}{GitHub v5}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-08-000040} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-08-000040&version=1} registers 5 selected statements, for Theorems 1, 3, and 4, Corollary 1.2, and Theorem 2 without the cited input, on tag \url{https://github.com/david44hello/paper_kolountzakis-lev-level-zero-tilings/tree/v2.03/lean} ). 11 of 13 checked statements are proved unconditionally (Theorems~1, 3, and~4, Corollaries~1.1 and~1.2, and Lemmas~2.1--2.4, 3.1, and~3.2, where the Lean statements leave out three details, in Theorem~3(2) that $c$ depends only on $p$ and $b-a$, in Theorem~4(2) that the base set comes from the construction of Theorem~1, and in Lemma~2.4 the explicit constants and the contraction map), and 2 (Theorem~2 and Proposition~3.5) are proved from two cited theorems (for the bound in Theorem~2(1), only when $D^-(\Lambda)>0$ is not known, Theorem~1.3 of Kolountzakis and Lev~\cite{KL21}, and for the inequality in Proposition~3.5(1), only there, Landau's density theorem~\cite{Lan67}) passed as theorem inputs (not formalized in Lean, and not custom Lean axioms).}
\setcounter{footnote}{2}

\section{Introduction}

We answer the Kolountzakis--Lev (2021) level-zero uniform-density problem~\cite[Sections~1.2 and~6.1]{KL21} in the negative: bounded-density translational tilings of $\R$ at level zero need not have uniform density.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, x=1.08cm, y=1.04cm, font=\small]
  \definecolor{failRed}{RGB}{198,52,52}
  \definecolor{failRedFill}{RGB}{244,186,186}
  \definecolor{slateFill}{RGB}{216,222,230}
  \definecolor{openGray}{RGB}{238,240,242}
  \definecolor{inkGray}{RGB}{82,88,96}

  \node[font=\bfseries\normalsize] at (7.90, 6.72) {Kolountzakis--Lev (2021) Level-Zero Uniform-Density Problem ($w = 0$, shifted gap $(a, b)$)};
  \node[font=\footnotesize, text=black!72] at (7.90, 6.32) {Nonzero level ($w \neq 0$): uniform density~\cite{KL96,KL21}. \quad Zero-adjacent ($a = 0$): uniform density~\cite[Lem.~3.2]{KL21}, $O(1)$ (Lem.~\ref{lem:isolated-origin}), lattice at $b = D^-$ (Thm.~\ref{thm:2}(2)).};

  \node[font=\bfseries\small] at (3.65, 5.76) {BEFORE (Prior Literature)};
  \node[font=\bfseries\small] at (12.15, 5.76) {AFTER (This Paper: Theorems~\ref{thm:1} \&~\ref{thm:2})};
  \draw[-{Stealth[length=2.8mm,width=2.2mm]}, line width=1.3pt, black!75] (7.22, 5.76) -- (8.58, 5.76);

  \begin{scope}[shift={(0.20, 0.78)}]
    \draw[black!35, rounded corners=3pt, fill=white, line width=0.6pt] (0.0, 0.0) rectangle (6.90, 4.74);
    \begin{scope}[shift={(1.20, 0.58)}, x=1.0cm, y=1.0cm]
      \fill[openGray] (0.0, 0.0) rectangle (5.25, 3.50);
      \draw[inkGray, dashed, line width=0.65pt] (0.0, 3.50) -- (5.25, 3.50) -- (5.25, 0.0);

      \draw[black!85, line width=2.5pt] (0.0, 0.0) -- (0.0, 3.50);
      \node[rotate=90, anchor=south, font=\scriptsize\bfseries, text=black!78] at (-0.38, 1.75) {$D^- = 0$ forbidden (\cite{KL21})};

      \node[font=\LARGE\bfseries, text=inkGray] at (2.68, 2.52) {?};
      \node[align=center, font=\footnotesize, text=black!86] at (2.68, 1.48) {\textbf{Open (\cite[\S1.2 \& \S6.1]{KL21}):}\\Must $\Lambda$ have uniform density?\\No bound linking $b - a$ and $D^-$};

      \draw[->, black!85, line width=0.9pt] (0.0, 0.0) -- (5.58, 0.0) node[below left, font=\footnotesize] {$D^-(\Lambda)$};
      \draw[->, black!85, line width=0.9pt] (0.0, 0.0) -- (0.0, 3.92) node[right, font=\footnotesize] {$b - a$ (gap length)};
      \node[below, font=\scriptsize] at (0.0, -0.08) {$0$};
      \draw[black!75] (3.00, -0.08) -- (3.00, 0.08);
      \node[below, font=\scriptsize] at (3.00, -0.08) {$1$};
      \draw[black!75] (-0.08, 3.00) -- (0.08, 3.00);
      \node[left, font=\scriptsize] at (-0.12, 3.00) {$1$};
    \end{scope}
  \end{scope}

  \draw[-{Stealth[length=3.0mm,width=2.4mm]}, line width=1.35pt, black!65] (7.38, 3.15) -- (8.42, 3.15);

  \begin{scope}[shift={(8.70, 0.78)}]
    \draw[black!35, rounded corners=3pt, fill=white, line width=0.6pt] (0.0, 0.0) rectangle (6.90, 4.74);
    \begin{scope}[shift={(1.20, 0.58)}, x=1.0cm, y=1.0cm]
      \fill[slateFill] (0.0, 0.0) -- (0.0, 3.50) -- (3.50, 3.50) -- cycle;
      \fill[pattern=north west lines, pattern color=black!48] (0.0, 0.0) -- (0.0, 3.50) -- (3.50, 3.50) -- cycle;

      \fill[openGray] (0.0, 0.0) -- (3.50, 3.50) -- (5.25, 3.50) -- (5.25, 2.625) -- cycle;
      \draw[inkGray, dashed, line width=0.6pt] (3.50, 3.50) -- (5.25, 3.50) -- (5.25, 2.625);

      \fill[failRedFill] (0.0, 0.0) -- (5.25, 2.625) -- (5.25, 0.0) -- cycle;
      \fill[pattern=north east lines, pattern color=failRed!58!black] (0.0, 0.0) -- (5.25, 2.625) -- (5.25, 0.0) -- cycle;

      \node[anchor=west, align=left, font=\scriptsize, text=black!90, fill=white, fill opacity=0.95, text opacity=1, draw=black!50, line width=0.55pt, rounded corners=2pt, inner sep=1.5pt] at (0.10, 2.94) {\textbf{FORBIDDEN}\\$b - a > D^-$\\(Thm.~\ref{thm:2}(1))};

      \draw[black!88, line width=2.0pt] (0.0, 0.0) -- (3.50, 3.50)
        node[pos=0.52, sloped, font=\scriptsize\bfseries, text=black!90, fill=white, fill opacity=0.96, text opacity=1, inner sep=1.2pt, rounded corners=1.2pt] {$b - a = D^-$};

      \draw[failRed!85!black, dashed, line width=1.25pt] (0.0, 0.0) -- (5.25, 2.625)
        node[pos=0.68, sloped, above, yshift=1.2pt, font=\scriptsize\bfseries, text=failRed!82!black, fill=white, fill opacity=0.96, text opacity=1, inner sep=1.2pt, rounded corners=1.2pt] {$b - a = \frac{1}{2}D^-$};

      \node[align=center, font=\scriptsize, text=inkGray] at (4.30, 3.06) {\textbf{? Open}\\non-uniform};

      \node[anchor=east, align=center, font=\tiny, text=failRed!78!black, fill=white, fill opacity=0.96, text opacity=1, draw=failRed!82!black, line width=0.75pt, rounded corners=2pt, inner sep=1.5pt] at (5.16, 0.62) {\textbf{DISPROVED (Thm.~\ref{thm:1})}\\All Beurling \& nested\\symmetric intervals};

      \draw[->, black!85, line width=0.9pt] (0.0, 0.0) -- (5.58, 0.0) node[below left, font=\footnotesize] {$D^-(\Lambda)$};
      \draw[->, black!85, line width=0.9pt] (0.0, 0.0) -- (0.0, 3.92) node[right, font=\footnotesize] {$b - a$ (gap length)};
      \node[below, font=\scriptsize] at (0.0, -0.08) {$0$};
      \draw[black!75] (3.00, -0.08) -- (3.00, 0.08);
      \node[below, font=\scriptsize] at (3.00, -0.08) {$1$};
      \draw[black!75] (-0.08, 3.00) -- (0.08, 3.00);
      \node[left, font=\scriptsize] at (-0.12, 3.00) {$1$};
    \end{scope}
  \end{scope}

  \draw[black!30, rounded corners=3pt, fill=white, line width=0.55pt] (0.20, 0.00) rectangle (15.60, 0.54);

  \fill[slateFill, draw=black!65, line width=0.7pt] (0.55, 0.15) rectangle (1.05, 0.39);
  \fill[pattern=north west lines, pattern color=black!50] (0.55, 0.15) rectangle (1.05, 0.39);
  \node[anchor=west, font=\scriptsize] at (1.16, 0.27) {\textbf{Forbidden} ($b - a > D^-$, Thm.~\ref{thm:2}(1))};

  \fill[failRedFill, draw=failRed!85!black, line width=0.85pt] (6.55, 0.15) rectangle (7.05, 0.39);
  \fill[pattern=north east lines, pattern color=failRed!80!black] (6.55, 0.15) rectangle (7.05, 0.39);
  \node[anchor=west, font=\scriptsize] at (7.16, 0.27) {\textbf{Disproved} (non-uniform, Thm.~\ref{thm:1})};

  \fill[openGray, draw=inkGray, dashed, line width=0.7pt] (12.30, 0.15) rectangle (12.80, 0.39);
  \node[anchor=west, font=\scriptsize] at (12.91, 0.27) {Open / unknown (?)};
\end{tikzpicture}%
}
\caption{Phase diagram of the Kolountzakis--Lev (2021) level-zero uniform-density problem in the $(D^-(\Lambda), b - a)$ plane for shifted spectral gaps $(a, b)$ ($a > 0$; at $a = 0$, uniform density holds by~\cite[Lemma~3.2]{KL21} and Lemma~\ref{lem:isolated-origin} upgrades this to $O(1)$ discrepancy, with single-lattice rigidity at $b = D^-$ by Theorem~\ref{thm:2}(2)). Prior published work ruled out only $D^- = 0$~\cite[Theorem~1.3]{KL21}; Theorem~\ref{thm:2}(1) forbids $b - a > D^-$ (see Figure~\ref{fig:thm2-phase} for shifted-gap equality examples) and Theorem~\ref{thm:1} disproves uniform density throughout $0 < b - a < \frac{1}{2}D^-$ for arbitrary prescribed Beurling and nested symmetric density intervals. See Figures~\ref{fig:decay-phase} and~\ref{fig:thm4-2d} for Theorems~\ref{thm:3} and~\ref{thm:4}, and Table~\ref{tab:before-after} for recent preprints~\cite{Bjo26,Bor26} (independent negative resolution in~\cite{Bor26}).}
\label{fig:before-after}
\end{figure}

Let $f \in L^1(\R)$ be a nonzero function and let $\Lambda \subset \R$ be a nonempty discrete set of \emph{bounded density}, meaning
\[
M(\Lambda) := \sup_{x \in \R} \#\bigl(\Lambda \cap [x, x+1)\bigr) < \infty.
\]
We say that $f + \Lambda$ is a \emph{tiling of $\R$ at level $w \in \C$} if
\begin{equation}\label{eq:tiling}
\sum_{\lambda \in \Lambda} f(x - \lambda) = w \qquad \text{for almost every } x \in \R,
\end{equation}
with the series converging absolutely almost everywhere.
When $f = \one_\Omega$ and $w = 1$, this reduces to a geometric tiling of $\R$ by translates of $\Omega$.
For general $f \in L^1(\R)$, translates may overlap and cancel harmonically, linking translational tiling to Fourier quasicrystals~\cite{KL21,Tse26}, uncertainty principles~\cite{HJ94}, sampling~\cite{Lan67,OU16}, and stealthy point processes~\cite{Bjo26}.

Since Leptin--M\"uller~\cite{LM91} and Kolountzakis--Lagarias~\cite{KL96}, a central question is how rigidly~\eqref{eq:tiling} constrains $\Lambda$.
At any \emph{nonzero} level $w \neq 0$, \cite[Lemma~2.3]{KL96} proved $\int_{\R} f \neq 0$ and existence of ordinary density, which Kolountzakis and Lev~\cite[Theorem~1.1]{KL21} upgraded to \emph{uniform density} with $D(\Lambda) = w / \int_{\R} f$:
\[
\#\bigl(\Lambda \cap [x, x+R)\bigr) = D(\Lambda)\,R + o(R) \qquad (R \to +\infty, \text{ uniformly in } x \in \R).
\]
At \emph{level zero} ($w = 0$), this formula breaks down.
Kolountzakis and Lagarias~\cite[Lemma~2.4 and p.~660]{KL96} proved $\int_{\R} f = 0$ for compactly supported tiles and conjectured it for all $f \in L^1(\R)$; Kolountzakis and Lev~\cite[Theorems~1.2 and~1.3]{KL21} proved that conjecture in full generality and showed further that every nonempty bounded-density level-zero tiling set $\Lambda \subset \R$ must be \emph{relatively dense} (meaning its lower Beurling density satisfies $D^-(\Lambda) > 0$), ruling out density-zero sets in dimension one.
In their 2021 \emph{Discrete Analysis} survey, Kolountzakis and Lev then posed the central open problem~\cite[Sections~1.2 and~6.1]{KL21}:
\begin{quote}
\emph{If $f + \Lambda$ is a bounded-density tiling of $\R$ at level zero---that is, $\Lambda$ admits a level-zero tiling by some nonzero $f \in L^1(\R)$, which is equivalent to $\widehat{\delta_\Lambda} = 0$ on some open interval $(a, b)$---must $\Lambda$ have a uniform density $D(\Lambda)$?}
\end{quote}
The question was made subtle by Lev~\cite{Lev22} (cited as~\cite[Theorem~1.4]{KL21}), who constructed a bounded-density set $\Lambda \subset \R$ admitting level-zero tilings yet no nonzero-level tiling at all, showing that the nonzero-level uniform-density theorem cannot be applied directly.
Because Lev's example was a perturbation of $\Z$ of uniform density~$1$, it remained open whether a spectral gap alone enforces uniform density.

An independent concurrent preprint by Boruszewski~\cite{Bor26} (December~3, 2026) also answers~\cite[Section~6.1]{KL21} in the negative.
Our independent diffeomorphism--Banach construction establishes four main results not addressed in~\cite{Bor26}: simultaneous prescription of arbitrary compact Beurling and nested symmetric density intervals across all alias-free half-windows up to $b - a < D^-/2$ (Theorem~\ref{thm:1} and Corollaries~\ref{cor:1.1}--\ref{cor:1.2}); the sharp universal spectral-gap bound $D^-(\Lambda) \ge b - a$ with deterministic zero-adjacent single-lattice rigidity (Theorem~\ref{thm:2}); the exact exponential versus stretched-exponential decay dichotomy with $O(1)$ discrepancy (Theorem~\ref{thm:3}); and parallelogram-free (Sidon) irreducible tilings in every dimension $d \ge 2$ with prescribed cube and Euclidean-ball spectra (Theorem~\ref{thm:4}).
Complementarily, \cite{Bor26} achieves arbitrary density ratios $D^+(\Lambda)/D^-(\Lambda) \in [1, \infty)$ on a fixed Schwartz tile around $\pm 1/3$, together with higher-dimensional relative-density characterizations, compact-support gap bounds, and radial 2D non-product superpositions (see Table~\ref{tab:before-after} and Section~\ref{sec:related}).

\subsection{Main results}
Figure~\ref{fig:before-after} and Table~\ref{tab:before-after} summarize our main results alongside prior work.
We now state our four main theorems in detail.

Throughout the paper, for $f \in L^1(\R^d)$ we normalize the Fourier transform by
\[
\widehat{f}(\xi) := \int_{\R^d} f(x)\, e^{-2\pi i x \cdot \xi}\, dx \qquad (\xi \in \R^d).
\]
More generally, in dimension $d \ge 1$, for a discrete set $\Lambda \subset \R^d$ of bounded density, meaning $M(\Lambda) := \sup_{x \in \R^d} \#(\Lambda \cap (x + [0, 1)^d)) < \infty$, the counting measure $\delta_\Lambda := \sum_{\lambda \in \Lambda} \delta_\lambda$ belongs to $\Sc'(\R^d)$, and its distributional Fourier transform $\widehat{\delta_\Lambda} \in \Sc'(\R^d)$ is defined by $\langle \widehat{\delta_\Lambda}, \varphi \rangle := \langle \delta_\Lambda, \widehat{\varphi} \rangle = \sum_{\lambda \in \Lambda} \widehat{\varphi}(\lambda)$ for $\varphi \in \Sc(\R^d)$.
We write $\widehat{\delta_\Lambda} = 0$ on an open set $U \subset \R^d$ if $\langle \widehat{\delta_\Lambda}, \varphi \rangle = 0$ for every $\varphi \in C_c^\infty(U)$.
In dimension one, define the \emph{Beurling (sliding-window) density spectrum} and \emph{symmetric density spectrum} of $\Lambda$ by
\begin{align*}
\ABeur(\Lambda) &:= \left\{L \in \R : \exists\, x_m \in \R,\; R_m \to +\infty \text{ with } \lim_{m \to \infty} \frac{\#(\Lambda \cap [x_m, x_m + R_m))}{R_m} = L\right\}, \\
\Asym(\Lambda) &:= \left\{L \in \R : \exists\, R_m \to +\infty \text{ with } \lim_{m \to \infty} \frac{\#(\Lambda \cap [-R_m, R_m])}{2R_m} = L\right\}.
\end{align*}
Its lower and upper Beurling densities are $D^-(\Lambda) := \min \ABeur(\Lambda)$ and $D^+(\Lambda) := \max \ABeur(\Lambda)$ (both attained since $\ABeur(\Lambda) \subset [0, M(\Lambda)]$ is nonempty and closed by diagonal extraction).
Thus $\Lambda$ has a \emph{uniform density} $D(\Lambda)$ if and only if $D^-(\Lambda) = D^+(\Lambda)$, and an \emph{ordinary (symmetric) density} $d(\Lambda)$ if and only if $\Asym(\Lambda)$ is a singleton.

\begin{theorem}[Negative resolution of~\cite{KL21}, prescribed density spectra, and multi-window gaps]\label{thm:1}
Let $0 < D^- \le d_- \le d_+ \le D^+ < \infty$, and let $[a, b]$ ($0 < a < b$) be any compact interval lying in an alias-free half-window of order $m \in \Z_{\ge 0}$:
\begin{equation}\label{eq:half-windows}
\mathrm{(I)}\;\; m D^+ < a < b < \Bigl(m + \tfrac{1}{2}\Bigr) D^-
\qquad\text{or}\qquad
\mathrm{(II)}\;\; \Bigl(m + \tfrac{1}{2}\Bigr) D^+ < a < b < (m + 1) D^-.
\end{equation}
In particular, $[a, b]$ may be any compact subinterval of $(0, D^-/2)$ for arbitrary $0 < D^- < D^+ < \infty$, and any compact subinterval of $(D^+/2, D^-)$ whenever $D^+ < 2 D^-$.
Then there exist a uniformly discrete set $\Lambda \subset \R$ and a nonzero real even Schwartz function $f \in \Sc(\R)$ with $\supp(\widehat{f}) \subset (-b, -a) \cup (a, b)$ such that:
\begin{enumerate}
\item the series $\sum_{\lambda \in \Lambda} f(x - \lambda)$ converges absolutely at every $x \in \R$ and uniformly on compact subsets of $\R$ (with global centered tail $\sup_{x \in \R} \sum_{|\lambda - x| > T} |f(x - \lambda)| \to 0$ as $T \to \infty$) with sum~$0$ everywhere;
\item $\widehat{\delta_\Lambda} = 0$ on $(-b, -a) \cup (a, b)$ in $\Sc'(\R)$;
\item $\ABeur(\Lambda) = [D^-, D^+]$ and simultaneously $\Asym(\Lambda) = [d_-, d_+]$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Best prior results (\emph{before}) versus main results of this paper (\emph{after}).}
\label{tab:before-after}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.47\textwidth}@{\hspace{1.4em}}>{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Open since Kolountzakis--Lev~\cite[\S1.2, \S6.1]{KL21} ($w \neq 0$ rigidity~\cite{KL96,KL21}; qualitative $D^-(\Lambda) > 0$~\cite[Thm.~1.3]{KL21}; uniform-density level-zero-only sets~\cite{Lev22}). Independently, Boruszewski~\cite{Bor26} (concurrent preprint, Dec.~3, 2026) refuted~\cite[\S6.1]{KL21} on $|t \pm 1/3| < 10^{-12}$ with arbitrary ratios $D^+(\Lambda)/D^-(\Lambda) \in [1, \infty)$ on a fixed Schwartz tile.
& \textbf{Theorem~\ref{thm:1} (Disproof of \cite[\S1.2, \S6.1]{KL21}):} Independent disproof realizing arbitrary prescribed compact intervals $\ABeur(\Lambda) = [D^-, D^+]$ and nested $\Asym(\Lambda) = [d_-, d_+]$ across all alias-free half-windows of every order $m \ge 0$ (up to $b - a < D^-/2$); separates $d(\Lambda)$ from $D(\Lambda)$ (Cor.~\ref{cor:1.1}) and gives an elementary proof of Lev's theorem (Cor.~\ref{cor:1.2}). \\
\midrule
Qualitative relative density $D^-(\Lambda) > 0$~\cite[Thm.~1.3]{KL21}; independently, Bj\"orklund~\cite{Bjo26} established lattice-induction characterizations and stealthy Delone realizations for stationary point processes whose Bartlett spectrum vanishes near~$0$.
& \textbf{Theorem~\ref{thm:2} (Sharp bound \& lattice rigidity):} Every nonempty bounded-density $\Lambda \subset \R$ with $\widehat{\delta_\Lambda}|_{(a,b)} = 0$ satisfies $D^-(\Lambda) \ge b - a$ (deterministic, no uniform separation); at $a = 0$ and $D^-(\Lambda) = b$, $\Lambda$ itself must be a single translated lattice $\lambda_0 + b^{-1}\Z$. \\
\midrule
Compact support forced periodic structure (signed/level-zero~\cite{KL96}; $w = 1$~\cite{LM91}); the decay threshold on the stretched-exponential scale was open.
& \textbf{Theorem~\ref{thm:3} (Decay-rate dichotomy):} Exponential decay $\int |f(x)| e^{\delta|x|}\,dx < \infty$ forces uniform density with $O(1)$ discrepancy (upgrading~\cite[Thm.~2.1, Lem.~3.2]{KL21}); every stretched-exponential rate $\exp(-c|x|^p)$ ($0 < p < 1$) refutes uniform density. \\
\midrule
Kolountzakis--Lev~\cite[\S1.2]{KL21} noted degenerate slices $\Gamma \times \{0\}$, and Boruszewski~\cite{Bor26} constructed non-product 2D superpositions $(\Lambda_1 \times \Z) \sqcup (\Z \times (\Lambda_2 + \frac{1}{2}))$ for radial tiles (which retain parallelograms); parallelogram-free irreducible tilings in $\R^d$ were not established.
& \textbf{Theorem~\ref{thm:4} (Higher dimensions $\R^d$, $d \ge 2$):} Uniformly discrete, relatively dense, non-radial level-zero Schwartz tilings in $\R^d$ realizing arbitrary cube and ball density intervals $[D^-, D^+]$ and nested $[d_-, d_+]$ with the zero-parallelogram (Sidon) property (no affine product decomposition or nonzero translation symmetry). \\
\bottomrule
\end{tabular}
\end{table}

Two immediate consequences follow directly.

\begin{corollary}[Separation of ordinary and uniform density]\label{cor:1.1}
For every $0 < D^- < D^+ < \infty$ and every $d \in [D^-, D^+]$, there exists a uniformly discrete set $\Lambda \subset \R$ tiling $\R$ at level zero by a nonzero real even Schwartz function such that its ordinary symmetric density $d(\Lambda) = d$ exists while its uniform density $D(\Lambda)$ does not exist.
\end{corollary}

\begin{corollary}[Elementary proof of Lev's theorem on level-zero-only sets~\cite{Lev22}; {\cite[Theorem~1.4]{KL21}}]\label{cor:1.2}
Every set $\Lambda$ given by Theorem~\ref{thm:1} with $D^- < D^+$ admits level-zero Schwartz tilings yet admits no tiling $g + \Lambda$ ($g \in L^1(\R)$) at any nonzero level $w \neq 0$.
\end{corollary}

Next, we upgrade Kolountzakis and Lev's qualitative relative-density theorem~\cite[Theorem~1.3]{KL21} ($D^-(\Lambda) > 0$) to the sharp quantitative bound in terms of the spectral-gap width, together with deterministic lattice rigidity at the zero-adjacent endpoint.

\begin{theorem}[Sharp spectral-gap lower density bound and deterministic lattice rigidity]\label{thm:2}
Let $\Lambda \subset \R$ be any nonempty set of bounded density (not necessarily uniformly discrete) such that $\widehat{\delta_\Lambda} = 0$ on an open interval $(a, b) \subset \R$.
\begin{enumerate}
\item \emph{(Sharp universal bound)} One has
\[
D^-(\Lambda) \;\ge\; b - a.
\]
The universal constant~$1$ is sharp: for every $s > 0$, the lattice $s^{-1}\Z$ has $D^-(s^{-1}\Z) = s$ and attains equality on $(0, s)$ and on every open interval $(ms, (m+1)s)$ ($m \in \Z$).
\item \emph{(Deterministic zero-adjacent lattice rigidity)} If $a = 0$ (i.e., $\widehat{\delta_\Lambda} = 0$ on $(0, b)$, or equivalently on $(-b, 0)$ by Hermitian symmetry) and $D^-(\Lambda) = b$, then $\Lambda$ itself must be a single translated lattice: $\Lambda = \lambda_0 + b^{-1}\Z$ for any $\lambda_0 \in \Lambda$.
\end{enumerate}
\end{theorem}

\needspace{5\baselineskip}
Between compact support (which forces periodic structure~\cite{KL96}, following~\cite{LM91} at $w = 1$) and Schwartz decay (Theorem~\ref{thm:1}), Theorem~\ref{thm:3} pinpoints the exact decay-rate threshold at exponential decay on the stretched-exponential scale.

\begin{theorem}[Exact exponential versus stretched-exponential decay dichotomy]\label{thm:3}
Let $\Lambda \subset \R$ be nonempty of bounded density.
\begin{enumerate}
\item \emph{(Exponential decay forces uniform density and $O(1)$ discrepancy)} If $f \in L^1(\R) \setminus \{0\}$ satisfies $\int_{\R} |f(x)| e^{\delta|x|}\,dx < \infty$ for some $\delta > 0$ and $f + \Lambda$ tiles $\R$ at level zero, then there exist $\eta > 0$ and $c_0 > 0$ such that $\widehat{\delta_\Lambda}|_{(-\eta, \eta)} = c_0 \delta_0$.
Consequently, $\Lambda$ has uniform density $D(\Lambda) = c_0$ with uniformly bounded discrepancy
\[
\sup_{x \in \R,\; R > 0} \bigl|\#(\Lambda \cap [x, x+R)) - c_0 R\bigr| \;<\; \infty,
\]
and $\Lambda$ also admits a nonzero-level Schwartz tiling $\theta + \Lambda = c_0$.
\item \emph{(Every stretched-exponential rate refutes uniform density)} Conversely, for every $p \in (0, 1)$, every $0 < D^- < D^+ < \infty$, and every $[a, b] \subset (0, D^-/2)$, there exist a constant $c = c(p, b - a) > 0$, a uniformly discrete set $\Lambda \subset \R$ with $D^-(\Lambda) = D^- < D^+ = D^+(\Lambda)$, and a nonzero real even $f \in \Sc(\R)$ satisfying
\[
|f(x)| \;\le\; 4\exp\bigl(-c |x|^p\bigr) \qquad (\forall x \in \R)
\]
such that $\sum_{\lambda \in \Lambda} f(x - \lambda) = 0$ everywhere with absolute convergence at every $x \in \R$, uniform convergence on compacta, and global centered tail decay.
\end{enumerate}
\end{theorem}

Finally, in higher dimensions $d \ge 2$, Kolountzakis and Lev~\cite[Section~1.2]{KL21} noted degenerate density-zero level-zero tilings such as $\Gamma \times \{0\}$, while reducible relatively dense non-uniform tilings follow trivially from one-dimensional periodic tilings via $\Z \times S \times \Z^{d-2}$ for arbitrary non-uniform $S \subset \R$.
To obtain genuinely higher-dimensional non-uniform tilings, we construct irreducible sets satisfying the zero-parallelogram property.
For $K \in \{\mathrm{cube}, \mathrm{ball}\}$, let $B_K(x, R)$ denote either the cube $x + [-R, R]^d$ (volume $(2R)^d$) or the open Euclidean ball $\{y \in \R^d : |y - x| < R\}$ (volume $\omega_d R^d$), and define $\ABeur^K(\Lambda)$ and $\Asym^K(\Lambda)$ as the sets of subsequential limits of $\#(\Lambda \cap B_K(x_m, R_m)) / \Vol_d(B_K(x_m, R_m))$ as $R_m \to \infty$ (with arbitrary $x_m \in \R^d$ for Beurling density and $x_m = 0$ for symmetric density).

\begin{theorem}[Higher-dimensional product and zero-parallelogram irreducible tilings]\label{thm:4}
Let $d \ge 2$, $0 < D^- \le d_- \le d_+ \le D^+ < \infty$, and $[a_1, b_1] \subset (0, D^-/2)$, and define the open axis-centered slab
\[
Q_{\mathrm{axis}}^* := \bigl((-b_1, -a_1) \cup (a_1, b_1)\bigr) \times \Bigl(-\tfrac{1}{4}, \tfrac{1}{4}\Bigr)^{d-1} \;\subset\; \R^d.
\]
\begin{enumerate}
\item \emph{(Product construction)} With $\Lambda_1 \subset \R$ from Theorem~\ref{thm:1} (for $[a_1, b_1]$), the product $\Lambda_{\mathrm{prod}} := \Lambda_1 \times \Z^{d-1}$ is uniformly discrete and relatively dense, satisfies $\widehat{\delta_{\Lambda_{\mathrm{prod}}}} = 0$ on $((-b_1, -a_1) \cup (a_1, b_1)) \times \R^{d-1}$, achieves $\ABeur^K(\Lambda_{\mathrm{prod}}) = [D^-, D^+]$ and $\Asym^K(\Lambda_{\mathrm{prod}}) = [d_-, d_+]$ for both $K = \mathrm{cube}$ and $K = \mathrm{ball}$, and admits no nonzero-level tiling when $D^- < D^+$.
\item \emph{(Zero-parallelogram total irreducibility)} For a suitably chosen $\Lambda_1$ from the construction of Theorem~\ref{thm:1}, writing $\Lambda_{\mathrm{prod}} = \{\mu_n : n \in \Z^d\}$ (with $\mu_n = (\lambda_{n_1}^{(1)}, n_2, \dots, n_d)$ for an enumeration $\Lambda_1 = \{\lambda_{n_1}^{(1)} : n_1 \in \Z\}$) and letting $e_1, e_2$ denote the first two standard basis vectors of $\R^d$, there exist real sequences $(\alpha_n), (\beta_n^{(2)}) \in \ell^2(\Z^d; \R)$ such that $\Lambda := \{\mu_n + \alpha_n e_1 + \beta_n^{(2)} e_2 : n \in \Z^d\} \subset \R^d$ is uniformly discrete and relatively dense, and satisfies:
\begin{enumerate}
\item $\widehat{\delta_\Lambda} = 0$ on $Q_{\mathrm{axis}}^*$ (in particular on open Euclidean balls in $\R^d$), so for every nonzero real even $F \in \Sc(\R^d)$ with $\supp(\widehat{F}) \subset Q_{\mathrm{axis}}^*$, $\sum_{\lambda \in \Lambda} F(x - \lambda) = 0$ everywhere with absolute convergence at every $x$, uniform convergence on compacta, and global centered tail decay;
\item $\ABeur^K(\Lambda) = [D^-, D^+]$ and $\Asym^K(\Lambda) = [d_-, d_+]$ for both $K = \mathrm{cube}$ and $K = \mathrm{ball}$;
\item \emph{(Zero-parallelogram property)} whenever $\lambda_1, \lambda_2, \lambda_3, \lambda_4 \in \Lambda$ satisfy $\lambda_1 + \lambda_4 = \lambda_2 + \lambda_3$, one has $\{\lambda_1, \lambda_4\} = \{\lambda_2, \lambda_3\}$.
In particular, $\Lambda$ is not an invertible affine image $A(\Gamma_1 \times \Gamma_2) + v$ ($A \in \mathrm{GL}_d(\R)$) of any nontrivial Cartesian product ($|\Gamma_1|, |\Gamma_2| \ge 2$), has trivial translation symmetry group $\{v \in \R^d : \Lambda + v = \Lambda\} = \{0\}$, and meets every hyperplane $\{x_2 = c\}$ in at most one point.
\end{enumerate}
\end{enumerate}
\end{theorem}

\subsection{Related literature and proof ingredients}\label{sec:related}
We place our results in the context of three recent preprints.
Methodologically, whereas Boruszewski~\cite{Bor26} (December~3, 2026) refutes~\cite[Section~6.1]{KL21} via a satellite-pair contraction localized on $|t \pm 1/3| < 10^{-12}$ (and builds radial 2D non-product superpositions $(\Lambda_1 \times \Z) \sqcup (\Z \times (\Lambda_2 + \frac{1}{2}))$), our diffeomorphism--Banach framework operates across every alias-free half-window of order $m \ge 0$ up to the two-band Landau barrier $b - a < D^-/2$ (Proposition~\ref{prop:obstructions}(1); see Table~\ref{tab:before-after} for the full side-by-side comparison of results).
For spectral-gap lower bounds and rigidity, Theorem~\ref{thm:2} is completely deterministic, requires neither stationarity nor uniform separation, applies to arbitrary shifted intervals $(a, b) \subset \R$, and proves single-lattice rigidity for $\Lambda$ itself; independently, Bj\"orklund~\cite{Bjo26} investigates stationary stealthy point processes (whose Bartlett spectrum vanishes near the origin), establishing stealthy Delone realizations with non-pure-point spectra and lattice-induction characterizations in the ergodic setting.
Finally, whereas the present paper resolves the bounded-density problem~\cite[Section~6.1]{KL21}, Tselishchev~\cite{Tse26} constructs a crystalline-type measure of unbounded density and applies it to compact-support tilings of unbounded density, addressing~\cite[Section~6.3]{KL21}.

All proofs are purely analytic and self-contained except for~\cite[Theorem~1.3]{KL21} and~\cite{Lan67}, relying otherwise only on classical Poisson summation on $\Sc(\R)$, Plancherel's theorem, Fubini--Tonelli, Banach's fixed-point theorem, the Paley--Wiener theorem (Theorem~\ref{thm:2}(1)), the classical structure theorem for distributions supported at a single point (Lemma~\ref{lem:isolated-origin}), and Hardy-space $H^1$ uniqueness~\cite{Gar07} (invoked in Remark~\ref{rem:weighted}).

\subsection{Convergence of Schwartz translation sums and organization}
For any bounded-density $\Lambda \subset \R^d$ and any $F \in \Sc(\R^d)$ (satisfying $|F(y)| \le C_F (1 + |y|)^{-(d+2)}$), partitioning $\R^d$ into unit shells $k \le |y| < k+1$ ($k \in \Z_{\ge 0}$, each containing $O_d(M(\Lambda)(k+1)^{d-1})$ points of $\Lambda - x$) gives the global centered tail bound
\begin{equation}\label{eq:centered-tail}
\sup_{x \in \R^d} \sum_{\substack{\lambda \in \Lambda \\ |\lambda - x| > T}} |F(x - \lambda)|
\;\le\; C_{F, d}\, M(\Lambda)\, (1 + T)^{-1} \longrightarrow 0 \qquad (T \to +\infty).
\end{equation}
Thus $\sum_{\lambda \in \Lambda} F(x - \lambda)$ converges absolutely at every $x \in \R^d$ and uniformly on compact subsets of $\R^d$.
(For a fixed enumeration of an infinite set $\Lambda$ and nonzero $F$, global uniform convergence on $\R^d$ cannot hold since $\sup_x |F(x - \lambda_n)| = \|F\|_\infty > 0$.)

The explicit six-subinterval diffeomorphism construction for Lemma~\ref{lem:diffeo}, the block-extraction proof of Lemma~\ref{lem:block-extraction} together with the sine-quotient bounds for Theorem~\ref{thm:2}(1), and the sliding and centered Euclidean-ball volume estimates for Theorem~\ref{thm:4}(1) are collected in Appendix~\ref{app:technical}.
Sections~\ref{sec:thm1}--\ref{sec:thm4} prove Theorems~\ref{thm:1}--\ref{thm:4} in order, and Section~\ref{sec:discussion} closes with a brief discussion and two natural open questions.

\section{Level-zero tilings without uniform density}\label{sec:thm1}

The construction behind Theorem~\ref{thm:1} has three steps.
First, we build an unperturbed set $\Lambda_0 = \phi(\Z)$ from an odd smooth diffeomorphism $\phi: \R \to \R$ whose slope $\phi'(t)$ cycles slowly across ultra-long constant-slope plateaus separated by exponentially widening ramps of scale $C_0$ (Figure~\ref{fig:thm1-mechanism}(a)).
Second, because the ramps carry total variation $O(1/C_0)$, two-step non-stationary Poisson summation represents $\widehat{\delta_{\Lambda_0}}$ on $J = [-b, -a] \cup [a, b]$ by a continuous Hermitian residual $F$ with $\|F\|_{L^2(J)} = O(1/C_0)$.
Third, whenever $[a, b]$ avoids the half-integer aliasing zones (Figure~\ref{fig:thm1-mechanism}(b)), $\Lambda_0$ is a uniform sampling frame for the Paley--Wiener space $PW_J := \{f \in L^2(\R) : \supp(\widehat{f}) \subseteq J\}$, giving a bounded right inverse $R$ to the linearized perturbation operator with norm independent of $C_0$.
Taking $C_0$ large lets Banach's fixed-point theorem produce a tiny $\ell^2$ shift $\alpha = (\alpha_n)$ that cancels $F$ identically on $J^\circ$ while preserving both density spectra.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, x=1.15cm, y=1.06cm, font=\small]
  \definecolor{curveBlue}{RGB}{30,90,175}
  \definecolor{failRed}{RGB}{198,52,52}
  \definecolor{failRedFill}{RGB}{246,192,192}
  \definecolor{openGray}{RGB}{238,240,242}
  \definecolor{inkGray}{RGB}{82,88,96}

  \begin{scope}[shift={(0, 4.55)}]
    \node[anchor=west, font=\bfseries\small] at (-1.55, 3.92) {(a) One cycle (even $k = 2j$) of the smooth slope profile $\psi(t) = \phi'(t)$ on $[T_{k-1}, T_k]$ {\normalfont\scriptsize (schematic, not to scale)}};

    \draw[->, line width=0.8pt] (0.0, 0.0) -- (14.5, 0.0) node[right, font=\scriptsize] {$t$};
    \draw[->, line width=0.8pt] (0.0, 0.0) -- (0.0, 3.45);
    \node[anchor=west, font=\scriptsize] at (0.14, 3.42) {$\psi(t) = \phi'(t)$};

    \foreach \y/\lbl in {0.65/{$u_{\min} = 1/D^+$}, 1.35/{$v_- = 1/d_+$}, 2.15/{$v_+ = 1/d_-$}, 2.85/{$u_{\max} = 1/D^-$}} {
      \draw[black!22, dashed, line width=0.5pt] (0.0, \y) -- (14.1, \y);
      \draw[black!70] (-0.08, \y) -- (0.08, \y);
      \node[anchor=east, font=\scriptsize] at (-0.12, \y) {\lbl};
    }

    \fill[curveBlue!8] (1.75, 0.02) rectangle (3.55, 3.28);
    \fill[curveBlue!8] (4.85, 0.02) rectangle (6.65, 3.28);
    \fill[curveBlue!18] (8.05, 0.02) rectangle (14.00, 3.28);

    \draw[curveBlue, line width=1.6pt]
      (0.0, 1.35) -- (0.65, 1.35)
      .. controls (1.15, 1.35) and (1.25, 0.65) .. (1.75, 0.65)
      -- (3.55, 0.65)
      .. controls (4.15, 0.65) and (4.25, 2.85) .. (4.85, 2.85)
      -- (6.65, 2.85)
      .. controls (7.25, 2.85) and (7.45, 2.15) .. (8.05, 2.15)
      -- (14.00, 2.15);

    \fill[curveBlue!85!black] (11.02, 2.15) circle (2.3pt);
    \node[above, font=\scriptsize, text=curveBlue!85!black] at (11.02, 2.26) {midpoint $R_j$ ($\phi'' = 0$)};

    \draw[white, line width=2.8pt] (0.28, -0.02) -- (0.40, 0.02);
    \draw[black!80, line width=0.7pt] (0.24, -0.10) -- (0.34, 0.10) (0.35, -0.10) -- (0.45, 0.10);
    \draw[white, line width=2.8pt] (12.40, -0.02) -- (12.52, 0.02);
    \draw[black!80, line width=0.7pt] (12.36, -0.10) -- (12.46, 0.10) (12.47, -0.10) -- (12.57, 0.10);

    \foreach \x/\lbl in {0.65/$T_{k-1}$, 1.75/$t_{k,0}$, 3.55/$t_{k,1}$, 4.85/$t_{k,2}$, 6.65/$t_{k,3}$, 8.05/$T_k'$, 14.00/$T_k$} {
      \draw[black!65] (\x, -0.09) -- (\x, 0.09);
      \node[anchor=north, font=\scriptsize] at (\x, -0.10) {\lbl};
    }

    \node[font=\scriptsize\bfseries, text=curveBlue!85!black] at (2.65, 0.30) {$I_k^-$ (len $P_k$)};
    \node[font=\scriptsize\bfseries, text=curveBlue!85!black] at (5.75, 3.12) {$I_k^+$ (len $P_k$)};
    \node[font=\scriptsize\bfseries, text=curveBlue!85!black, align=center] at (11.02, 1.05) {Main plateau $I_k^{\mathrm{main}}$ (length $L_k \gg T_k'$)\\controls $\Asym(\Lambda) = [d_-, d_+]$};
    \node[font=\tiny, text=black!75, align=center] at (1.16, 1.76) {ramp\\$W_{3k-2}$};
    \node[font=\tiny, text=black!75, align=center] at (3.92, 2.38) {ramp\\$W_{3k-1}$};
    \node[font=\tiny, text=black!75, align=center, fill=white, inner sep=1pt] at (7.25, 3.06) {ramp $W_{3k}$};
  \end{scope}

  \begin{scope}[shift={(0, 0.0)}]
    \node[anchor=west, font=\bfseries\small] at (-1.55, 3.38) {(b) Positive frequency axis ($D^- = 0.80,\; D^+ = 1.00$): alias-free half-windows vs.\ aliasing zones};
    \node[anchor=west, font=\scriptsize, text=black!75] at (-1.55, 2.94) {Red NE-hatched: Thm.~\ref{thm:1} non-uniform half-windows; dotted gray: half-integer aliasing zones $\frac{k}{2}[D^-, D^+]$ (Lem.~\ref{lem:frame}(1), Prop.~\ref{prop:obstructions}(2))};

    \fill[failRedFill, draw=failRed!80!black, line width=0.8pt] (0.0, 0.72) rectangle (2.72, 2.02);
    \fill[pattern=north east lines, pattern color=failRed!45!black] (0.0, 0.72) rectangle (2.72, 2.02);
    \node[fill=white, fill opacity=0.92, text opacity=1, rounded corners=1.2pt, inner sep=1.4pt, align=center, font=\scriptsize, text=failRed!70!black] at (1.36, 1.66) {\textbf{(I), $m=0$}\\$(0, \tfrac{1}{2}D^-)$};

    \fill[openGray, draw=inkGray, dashed, line width=0.65pt] (2.72, 0.72) rectangle (3.40, 2.02);
    \fill[pattern=dots, pattern color=black!48] (2.72, 0.72) rectangle (3.40, 2.02);

    \fill[failRedFill, draw=failRed!80!black, line width=0.8pt] (3.40, 0.72) rectangle (5.44, 2.02);
    \fill[pattern=north east lines, pattern color=failRed!45!black] (3.40, 0.72) rectangle (5.44, 2.02);
    \node[fill=white, fill opacity=0.92, text opacity=1, rounded corners=1.2pt, inner sep=1.4pt, align=center, font=\scriptsize, text=failRed!70!black] at (4.42, 1.37) {\textbf{(II), $m=0$}\\$(\tfrac{1}{2}D^+, D^-)$};

    \fill[openGray, draw=inkGray, dashed, line width=0.65pt] (5.44, 0.72) rectangle (6.80, 2.02);
    \fill[pattern=dots, pattern color=black!48] (5.44, 0.72) rectangle (6.80, 2.02);

    \fill[failRedFill, draw=failRed!80!black, line width=0.8pt] (6.80, 0.72) rectangle (8.16, 2.02);
    \fill[pattern=north east lines, pattern color=failRed!45!black] (6.80, 0.72) rectangle (8.16, 2.02);
    \node[fill=white, fill opacity=0.95, text opacity=1, draw=failRed!80!black, line width=0.55pt, rounded corners=1.2pt, inner sep=1.3pt, font=\tiny, text=failRed!75!black] at (7.48, 2.54) {\textbf{(I), $m=1$}};
    \draw[->, failRed!80!black, line width=0.65pt] (7.48, 2.34) -- (7.48, 1.96);

    \fill[openGray, draw=inkGray, dashed, line width=0.65pt] (8.16, 0.72) rectangle (10.20, 2.02);
    \fill[pattern=dots, pattern color=black!48] (8.16, 0.72) rectangle (10.20, 2.02);

    \fill[failRedFill, draw=failRed!80!black, line width=0.8pt] (10.20, 0.72) rectangle (10.88, 2.02);
    \fill[pattern=north east lines, pattern color=failRed!45!black] (10.20, 0.72) rectangle (10.88, 2.02);
    \node[fill=white, fill opacity=0.95, text opacity=1, draw=failRed!80!black, line width=0.55pt, rounded corners=1.2pt, inner sep=1.3pt, font=\tiny, text=failRed!75!black] at (10.54, 2.54) {\textbf{(II), $m=1$}};
    \draw[->, failRed!80!black, line width=0.65pt] (10.54, 2.34) -- (10.54, 1.96);

    \fill[openGray, draw=inkGray, dashed, line width=0.65pt] (10.88, 0.72) rectangle (13.60, 2.02);
    \fill[pattern=dots, pattern color=black!48] (10.88, 0.72) rectangle (13.60, 2.02);

    \draw[black, line width=1.8pt] (0.55, 1.14) -- (2.15, 1.14);
    \fill[black] (0.55, 1.14) circle (1.7pt) (2.15, 1.14) circle (1.7pt);
    \node[font=\tiny\bfseries, fill=white, fill opacity=0.94, text opacity=1, inner sep=0.9pt, rounded corners=1pt] at (1.35, 0.93) {$[a,b]$};

    \draw[->, line width=0.8pt] (0.0, 0.72) -- (14.4, 0.72) node[right, font=\scriptsize] {$\xi$};
    \node[font=\scriptsize, text=black!65] at (13.95, 1.37) {$\cdots$};
    \foreach \x/\dx/\lbl in {0.0/0pt/$0$, 2.72/-3pt/$\tfrac{1}{2}D^-$, 3.40/3pt/$\tfrac{1}{2}D^+$, 5.44/0pt/$D^-$, 6.80/0pt/$D^+$, 8.16/0pt/$\tfrac{3}{2}D^-$, 10.20/-3.5pt/$\tfrac{3}{2}D^+$, 10.88/3.5pt/$2D^-$, 13.60/0pt/$2D^+$} {
      \draw[black!75] (\x, 0.64) -- (\x, 0.80);
      \node[anchor=north, font=\scriptsize, xshift=\dx] at (\x, 0.58) {\lbl};
    }

    \node[above, font=\scriptsize, text=black!75] at (3.06, 2.10) {$\frac{1}{2}[D^-, D^+]$};
    \node[above, font=\scriptsize, text=black!75] at (6.12, 2.10) {$[D^-, D^+]$};
    \node[above, font=\scriptsize, text=black!75] at (9.18, 2.10) {$\frac{3}{2}[D^-, D^+]$};
    \node[above, font=\scriptsize, text=black!75] at (12.24, 2.10) {$2[D^-, D^+]$};
  \end{scope}
\end{tikzpicture}%
}
\caption{Anatomy of the Theorem~\ref{thm:1} construction. (a)~Schematic slope profile $\psi = \phi'$ across one even cycle $[T_{k-1}, T_k]$ (explicit parameters $T_k, t_{k,i}, W_j, P_k, L_k$ defined in Appendix~\ref{app:diffeo}; double slashes indicate scale breaks since $L_k \gg T_k'$): light-blue extreme plateaus $I_k^\pm$ produce $\ABeur = [D^-, D^+]$, while the deeper-blue dominant plateau $I_k^{\mathrm{main}}$ (with midpoint $R_j$ where $\phi''(\pm R_j) = 0$) controls $\Asym = [d_-, d_+]$. (b)~On the positive frequency axis, the red NE-hatched alias-free half-windows~(I) and~(II) of every order $m \ge 0$ sit cleanly between the dotted light-gray half-integer aliasing zones $\frac{k}{2}[D^-, D^+]$ (whose plateau endpoints are exact sampling obstructions by Proposition~\ref{prop:obstructions}(2) and whose interiors encounter ramp stationary phase in Lemma~\ref{lem:frame}(1)).}
\label{fig:thm1-mechanism}
\end{figure}

Fix $0 < D^- \le d_- \le d_+ \le D^+ < \infty$ (the non-uniform regime has $D^- < D^+$, while $D^- = D^+$ is covered uniformly by $\Delta = 0$) and a compact interval $[a, b]$ ($0 < a < b$) satisfying~\eqref{eq:half-windows} for some $m \in \Z_{\ge 0}$.
Set
\[
u_{\min} := \frac{1}{D^+} \le v_- := \frac{1}{d_+} \le v_+ := \frac{1}{d_-} \le u_{\max} := \frac{1}{D^-},
\qquad \Delta := u_{\max} - u_{\min} \ge 0,
\]
$J := [-b, -a] \cup [a, b]$, and $J^\circ := (-b, -a) \cup (a, b)$.

\begin{lemma}[Smooth 3-plateau cycle diffeomorphism and exact density spectra]\label{lem:diffeo}
Fix the $C^\infty$ transition function
\[
\psi_0(u) := \begin{cases} \exp\!\left(-\dfrac{1}{u(1-u)}\right), & u \in (0, 1), \\ 0, & u \notin (0, 1), \end{cases}
\qquad
\eta_0(u) := \frac{\int_{-\infty}^u \psi_0(v)\,dv}{\int_0^1 \psi_0(v)\,dv},
\]
and set $M_r := \max_{u \in [0, 1]} |\eta_0^{(r)}(u)| < \infty$ ($r \ge 1$).
For every scale parameter $C_0 \ge 1$, there exists an odd, strictly increasing $C^\infty$ diffeomorphism $\phi: \R \to \R$ with $\phi(0) = 0$ such that:
\begin{enumerate}
\item $u_{\min} \le \phi'(t) \le u_{\max}$ for all $t \in \R$, and $\|\phi^{(r)}\|_\infty \le \Delta\, M_{r-1} (2C_0)^{-(r-1)} < \infty$ for all $r \ge 2$;
\item there exists a sequence $R_j \to +\infty$ with $\phi'(\pm R_j) = v_+$ and $\phi''(\pm R_j) = 0$ for all $j \ge 1$;
\item the total ramp variations satisfy
\[
\int_{\R} |\phi'''(t)|\,dt \le \frac{2\Delta M_2}{C_0},
\qquad
\int_{\R} (\phi''(t))^2\,dt \le \frac{2\Delta^2 M_1^2}{C_0};
\]
\item for $\Lambda_0 := \{\lambda_n := \phi(n) : n \in \Z\}$, consecutive gaps lie in $[u_{\min}, u_{\max}]$; moreover, for every real sequence $\alpha = (\alpha_n)_{n \in \Z}$ with $\|\alpha\|_\infty \le \delta < \frac{1}{4D^+}$, the perturbed set $\Lambda := \{\lambda_n + \alpha_n : n \in \Z\}$ is uniformly discrete (with consecutive gaps in $[\frac{1}{2D^+}, \frac{1}{D^-} + \frac{1}{2D^+}]$) and satisfies
\[
\ABeur(\Lambda) = [D^-, D^+] \qquad\text{and}\qquad \Asym(\Lambda) = [d_-, d_+].
\]
\end{enumerate}
\end{lemma}

The explicit 6-subinterval cycle construction and density-spectrum verification for Lemma~\ref{lem:diffeo} are given in Appendix~\ref{app:diffeo}.

\begin{lemma}[Two-step non-stationary Poisson summation and $O(1/C_0)$ spectral residual]\label{lem:poisson}
Let $m \in \Z_{\ge 0}$, let $m D^+ < a < b < (m + 1) D^-$, and let $\phi$ and $\Lambda_0 = \phi(\Z)$ be as in Lemma~\ref{lem:diffeo}.
Set $\gamma_0 := \min\bigl(\frac{a}{D^+} - m,\; (m+1) - \frac{b}{D^-}\bigr) > 0$.
Then there exists a continuous Hermitian-symmetric function $F \in C(J)$ (meaning $F(-\xi) = \overline{F(\xi)}$) such that
\[
\langle \widehat{\delta_{\Lambda_0}}, \varphi \rangle = \int_J \varphi(\xi)\, F(\xi)\, d\xi
\qquad\text{for all } \varphi \in C_c^\infty(J^\circ),
\]
with explicit uniform bounds
\[
\|F\|_{L^\infty(J)} \le \frac{K_0}{C_0},
\qquad
\|F\|_{L^2(J)} \le \sqrt{2(b - a)}\,\frac{K_0}{C_0},
\]
where $K_0 = K_0(a, b, m, D^-, D^+, \eta_0) \ge 0$ is independent of $C_0$ (with $K_0 = 0$ in the degenerate constant-slope case $D^- = D^+$); explicitly,
\[
K_0 := \frac{1}{2\pi^2}\left[b\Delta M_2\left(\frac{4m+3}{\gamma_0^3} + 4\right) + 3b^2 \Delta^2 M_1^2\left(\frac{4m+3}{\gamma_0^4} + 4\right)\right].
\]
\end{lemma}

\begin{proof}
Fix $\varphi \in C_c^\infty(J^\circ)$ and put $h(t) := \widehat{\varphi}(\phi(t))$.
Because $\widehat{\varphi} \in \Sc(\R)$, $|\phi(t)| \ge u_{\min}|t|$, and $\|\phi^{(r)}\|_\infty < \infty$ for all $r \ge 1$ (Lemma~\ref{lem:diffeo}(1)), Fa\`a di Bruno's formula shows $h \in \Sc(\R)$.
Classical Poisson summation on $\Sc(\R)$ (evaluating the $1$-periodic function $\sum_n h(t+n)$ at $t = 0$ and replacing $k$ by $-k$) gives
\[
\langle \widehat{\delta_{\Lambda_0}}, \varphi \rangle
= \sum_{n \in \Z} \widehat{\varphi}(\phi(n))
= \sum_{k \in \Z} \int_{\R} \widehat{\varphi}(\phi(t))\, e^{2\pi i k t}\, dt.
\]
For $k \in \Z$ and $(t, \xi) \in \R \times J$, write $\Phi_{k,\xi}(t) := \xi \phi(t) - k t$.
Since $|\xi| \in [a, b]$ and $\phi'(t) \in [1/D^+, 1/D^-]$, we have $|\xi\phi'(t)| \in [m + \gamma_0, m + 1 - \gamma_0] \subset (m, m+1)$.
Hence $|\Phi'_{k,\xi}(t)| \ge \gamma_0$ for $|k| \le 2m + 1$, and $|\Phi'_{k,\xi}(t)| \ge |k| - (m+1) \ge |k|/2$ for $|k| \ge 2m + 2$.

Define on $\R \times J$:
\begin{align*}
U_{k,\xi}(t) &:= e^{-2\pi i \Phi_{k,\xi}(t)} \left(\frac{i}{2\pi \Phi'_{k,\xi}(t)} - \frac{\Phi''_{k,\xi}(t)}{4\pi^2 (\Phi'_{k,\xi}(t))^3}\right), \\
g_2(t, \xi, k) &:= \frac{1}{4\pi^2}\left(\frac{\xi \phi'''(t)}{(\xi\phi'(t) - k)^3} - \frac{3\xi^2 (\phi''(t))^2}{(\xi\phi'(t) - k)^4}\right).
\end{align*}
Direct differentiation verifies $\frac{d}{dt} U_{k,\xi}(t) = e^{-2\pi i \Phi_{k,\xi}(t)}(1 - g_2(t, \xi, k))$, so $e^{-2\pi i \Phi_{k,\xi}(t)} = \frac{d}{dt} U_{k,\xi}(t) + e^{-2\pi i \Phi_{k,\xi}(t)} g_2(t, \xi, k)$.
Using the sequence $R_j \to +\infty$ from Lemma~\ref{lem:diffeo}(2) (where $\phi'(\pm R_j) = v_+$ and $\phi''(\pm R_j) = 0$) and Fubini's theorem on $[-R_j, R_j] \times J$,
\[
\int_{\R} \widehat{\varphi}(\phi(t))\, e^{2\pi i k t}\, dt
= \lim_{j \to \infty}\left(B_{k,j} + \int_J \varphi(\xi) \int_{-R_j}^{R_j} e^{-2\pi i \Phi_{k,\xi}(t)} g_2(t, \xi, k)\,dt\,d\xi\right),
\]
where $B_{k,j} := \int_J \varphi(\xi)[U_{k,\xi}(t)]_{-R_j}^{R_j}\,d\xi$.
Setting $\psi_k(\xi) := \frac{i\varphi(\xi)}{2\pi(\xi v_+ - k)} \in C_c^\infty(J^\circ) \subset \Sc(\R)$ (independent of $j$) and using $\phi''(\pm R_j) = 0$ and $\phi(-R_j) = -\phi(R_j)$ yields $B_{k,j} = e^{2\pi i k R_j}\widehat{\psi_k}(\phi(R_j)) - e^{-2\pi i k R_j}\widehat{\psi_k}(-\phi(R_j)) \to 0$ as $j \to \infty$.

Set $d_k := \inf_{(t, \xi) \in \R \times J} |\Phi'_{k,\xi}(t)|$.
By Lemma~\ref{lem:diffeo}(3), for every $\xi \in J$ and $k \in \Z$,
\[
\int_{\R} |g_2(t, \xi, k)|\,dt \le \frac{1}{2\pi^2 C_0}\left(\frac{b \Delta M_2}{d_k^3} + \frac{3 b^2 \Delta^2 M_1^2}{d_k^4}\right).
\]
Thus $F_k(\xi) := \int_{\R} e^{-2\pi i \Phi_{k,\xi}(t)} g_2(t, \xi, k)\,dt \in C(J)$ by Dominated Convergence, and hence
\[
\int_{\R} \widehat{\varphi}(\phi(t)) e^{2\pi i k t}\,dt = \int_J \varphi(\xi) F_k(\xi)\,d\xi.
\]
Using $\sum_{k=2}^\infty k^{-3} \le \frac{1}{8} + \int_2^\infty x^{-3}\,dx = \frac{1}{4}$ and $\sum_{k=2}^\infty k^{-4} \le \frac{1}{16} + \int_2^\infty x^{-4}\,dx = \frac{5}{48}$, we have
\[
\sum_{k \in \Z} d_k^{-p}
\le \frac{4m+3}{\gamma_0^p} + 2 \sum_{k \ge 2m+2} \left(\frac{k}{2}\right)^{-p}
\le \frac{4m+3}{\gamma_0^p} + 4 \qquad (p \in \{3, 4\}),
\]
whence $\sum_{k \in \Z} \|F_k\|_{L^\infty(J)} \le K_0/C_0$.
Therefore $F := \sum_{k \in \Z} F_k \in C(J)$ converges uniformly on $J$, giving $\langle \widehat{\delta_{\Lambda_0}}, \varphi \rangle = \int_J \varphi F$, $\|F\|_{L^\infty(J)} \le K_0/C_0$, and $\|F\|_{L^2(J)} \le \sqrt{2(b-a)}\, K_0 / C_0$.
Finally, $\Phi_{-k,-\xi} = -\Phi_{k,\xi}$ and $g_2(t, -\xi, -k) = g_2(t, \xi, k) \in \R$ imply $F_{-k}(-\xi) = \overline{F_k(\xi)}$, so $F(-\xi) = \overline{F(\xi)}$.
\end{proof}

\begin{lemma}[Two-sided frame bounds and uniform right inverse]\label{lem:frame}
Let $H_J := L^2_{\mathrm{Herm}}(J) := \{g \in L^2(J; \C) : g(-\xi) = \overline{g(\xi)} \text{ a.e.}\}$ with real inner product $\langle g_1, g_2 \rangle_{H_J} := \int_J g_1(\xi)\overline{g_2(\xi)}\,d\xi$, and define $A: H_J \to \ell^2(\Z; \R)$ by $(Ag)_n := \int_J g(\xi) e^{2\pi i \lambda_n \xi}\,d\xi$.
\begin{enumerate}
\item \emph{(Unified asymptotically sharp frame bound across all half-windows~\eqref{eq:half-windows})} Suppose $[a, b]$ satisfies~\eqref{eq:half-windows} for some $m \in \Z_{\ge 0}$, and $\Lambda_0 = \phi(\Z)$ is as in Lemma~\ref{lem:diffeo}.
Then there exists $K_{\mathrm{fr}} = K_{\mathrm{fr}}(a, b, m, D^-, D^+, \eta_0) \ge 0$, independent of $C_0$, such that for every $g \in H_J$:
\[
\left(D^- - \frac{K_{\mathrm{fr}}}{C_0}\right)\|g\|_{H_J}^2
\;\le\; \|Ag\|_{\ell^2}^2
\;\le\; \left(D^+ + \frac{K_{\mathrm{fr}}}{C_0}\right)\|g\|_{H_J}^2.
\]
\item \emph{(Explicit $C_0$-independent Wirtinger--Bernstein frame bound)} For every $0 < b < D^-/2$, on the space $H := L^2_{\mathrm{Herm}}([-b, b])$ (which contains $H_J$ when $[a, b] \subset (0, D^-/2)$), for every bi-infinite strictly increasing sequence $\Lambda_0 = \{\lambda_n\}_{n \in \Z}$ with consecutive gaps in $[1/D^+, 1/D^-]$ (requiring no underlying diffeomorphism or smoothness),
\[
D^-\!\left(1 - \frac{2b}{D^-}\right)^2 \|g\|_H^2
\;\le\; \sum_{n \in \Z} \left|\int_{-b}^b g(\xi) e^{2\pi i \lambda_n \xi}\,d\xi\right|^2
\;\le\; D^+\!\left(1 + \frac{2b}{D^-}\right)^2 \|g\|_H^2.
\]
\item \emph{(Uniform right inverse)} Whenever $A_{\mathrm{fr}} \|g\|_{H_J}^2 \le \|Ag\|_{\ell^2}^2 \le B_{\mathrm{fr}} \|g\|_{H_J}^2$ holds with $0 < A_{\mathrm{fr}} \le B_{\mathrm{fr}} < \infty$---in particular, from~(1) with $A_{\mathrm{fr}} = D^-/2$ and $B_{\mathrm{fr}} = 2D^+$ whenever $C_0 \ge \max(2K_{\mathrm{fr}}/D^-, K_{\mathrm{fr}}/D^+)$---the adjoint $(A^*\alpha)(\xi) = \sum_{n \in \Z} \alpha_n e^{-2\pi i \lambda_n \xi}$ converges in $H_J$, and the linearized operator $L(\alpha)(\xi) := -2\pi i \xi (A^*\alpha)(\xi)$ admits a bounded real-linear right inverse $R: H_J \to \ell^2(\Z; \R)$ satisfying
\[
L \circ R = \mathrm{Id}_{H_J},
\qquad
\|R\| \le C_R := \frac{1}{2\pi a \sqrt{A_{\mathrm{fr}}}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(1).} Take first $g \in C_c^\infty(J^\circ) \cap H_J$ (dense in $H_J$), and put $f(u) := \int_J g(\xi) e^{2\pi i u \xi}\,d\xi \in \Sc(\R)$.
Then $|f(\phi(t))|^2 \in \Sc(\R)$ by Fa\`a di Bruno, so Poisson summation gives
\[
\|Ag\|_{\ell^2}^2 = \sum_{n \in \Z} |f(\phi(n))|^2 = \int_{\R} |f(\phi(t))|^2\,dt + \sum_{k \in \Z \setminus \{0\}} \int_{\R} |f(\phi(t))|^2 e^{2\pi i k t}\,dt.
\]
For $k = 0$, substituting $u = \phi(t)$ ($D^- \le 1/\phi' \le D^+$) and applying Plancherel gives $D^- \|g\|_{H_J}^2 \le \int_{\R} |f(\phi(t))|^2\,dt \le D^+ \|g\|_{H_J}^2$.
For $k \neq 0$, write $|f(u)|^2 = \int_{J-J} G(\omega) e^{2\pi i u \omega}\,d\omega$, where $G(\omega) := \int_{\R} g(\eta + \omega)\overline{g(\eta)}\,d\eta \in C_c^\infty(J^\circ - J^\circ)$ satisfies $|G(\omega)| \le \|g\|_{H_J}^2$ by Cauchy--Schwarz, and $J - J = [-(b-a), b-a] \cup [-2b, -2a] \cup [2a, 2b]$ has measure $|J - J| \le 6(b-a)$.
For every $k \neq 0$, $\omega \in J - J$, and $t \in \R$:
\begin{itemize}
\item on $[-(b-a), b-a]$, both cases of~\eqref{eq:half-windows} give $b - a < \frac{1}{2} D^-$ (since $D^+ \ge D^-$), so $|\omega\phi'(t)| \le \frac{b-a}{D^-} < \frac{1}{2}$ and $|\omega\phi'(t) + k| \ge |k| - \frac{1}{2} \ge \frac{1}{2}|k|$;
\item on $\pm[2a, 2b]$, case~(I) gives $2m < \frac{2a}{D^+} \le |\omega\phi'(t)| \le \frac{2b}{D^-} < 2m + 1$, while case~(II) gives $2m+1 < \frac{2a}{D^+} \le |\omega\phi'(t)| \le \frac{2b}{D^-} < 2m + 2$.
In both cases $|\omega\phi'(t)|$ stays strictly inside $[r + \delta_*, r + 1 - \delta_*] \subset (r, r+1)$ where $r \in \{2m, 2m+1\}$ and $\delta_* := \min\bigl(\frac{2a}{D^+} - r,\; r + 1 - \frac{2b}{D^-}\bigr) > 0$, so $|\omega\phi'(t) + k| \ge c_1 |k|$ for all $k \neq 0$ with $c_1 := \min(\frac{1}{2}, \frac{\delta_*}{r+1}, \frac{1}{r+2}) > 0$.
\end{itemize}
Truncating to $[-R_j, R_j]$ (Lemma~\ref{lem:diffeo}(2)) and integrating by parts twice using
\[
\frac{d}{dt}\!\left[e^{2\pi i \Psi}\left(\frac{1}{2\pi i \Psi'} + \frac{\Psi''}{(2\pi i)^2 (\Psi')^3}\right)\right]
= e^{2\pi i \Psi}\left(1 - \frac{1}{4\pi^2}\left[\frac{\Psi'''}{(\Psi')^3} - \frac{3(\Psi'')^2}{(\Psi')^4}\right]\right)
\]
for $\Psi(t) = \omega\phi(t) + kt$ (the first-IBP boundary terms decay super-polynomially since $\frac{G(\omega)}{2\pi i(\omega v_+ + k)} \in C_c^\infty(J^\circ - J^\circ)$, while the second-IBP boundary terms vanish identically because $\phi''(\pm R_j) = 0$) yields
\[
\int_{\R} |f(\phi(t))|^2 e^{2\pi i k t}\,dt
= \frac{1}{4\pi^2} \int_{J-J} G(\omega) \int_{\R} e^{2\pi i(\omega\phi(t) + kt)} \left(\frac{\omega\phi'''(t)}{(\omega\phi'(t)+k)^3} - \frac{3\omega^2(\phi''(t))^2}{(\omega\phi'(t)+k)^4}\right) dt\,d\omega.
\]
Applying Lemma~\ref{lem:diffeo}(3), $|G(\omega)| \le \|g\|_{H_J}^2$, $|\omega| \le 2b$, $|J-J| \le 6(b-a)$, and $\sum_{k \neq 0} |k|^{-3} \le 3$ gives $|\sum_{k \neq 0} \int |f(\phi(t))|^2 e^{2\pi i k t}\,dt| \le (K_{\mathrm{fr}}/C_0)\|g\|_{H_J}^2$.
By continuity, $A$ extends from $C_c^\infty(J^\circ) \cap H_J$ to all of $H_J$ (agreeing pointwise with $(Ag)_n = \int_J g(\xi) e^{2\pi i \lambda_n \xi}\,d\xi$), transferring both bounds to all $g \in H_J$.

\emph{Part~(2).} First recall the one-dimensional Wirtinger inequality: for $u \in C^1([0, \ell]; \R)$ with $u(0) = 0$, reflect $u$ evenly across $\ell$ to $[0, 2\ell]$ (piecewise $C^1$ with $u(0) = u(2\ell) = 0$) and expand in the orthonormal sine basis $\{\frac{1}{\sqrt{\ell}}\sin(\frac{k\pi x}{2\ell})\}_{k \ge 1}$; Parseval gives $\int_0^\ell |u'|^2 = \frac{1}{2}\sum_{k=1}^\infty (\frac{k\pi}{2\ell})^2 |c_k|^2 \ge (\frac{\pi}{2\ell})^2 \int_0^\ell |u|^2$.
For $g \in H$, the function $f(x) := \int_{-b}^b g(\xi) e^{2\pi i x \xi}\,d\xi$ (real-valued since $g \in H$) satisfies $\|f\|_2 = \|g\|_H$ and $\|f'\|_2 \le 2\pi b \|f\|_2$.
Partition $\R = \bigsqcup_n I_n$ by midpoints $m_n = (\lambda_n + \lambda_{n+1})/2$; each $|I_n| \in [1/D^+, 1/D^-]$, and each of the two subintervals $[m_{n-1}, \lambda_n]$ and $[\lambda_n, m_n]$ of $I_n$ has length at most $\frac{1}{2D^-}$.
Defining $s(x) := f(\lambda_n)$ on $I_n$, applying Wirtinger to $t \mapsto f(\lambda_n \pm t) - f(\lambda_n)$ on both subintervals $[m_{n-1}, \lambda_n]$ and $[\lambda_n, m_n]$ of every $I_n$ gives $\|f - s\|_2 \le \frac{1}{\pi D^-}\|f'\|_2 \le \frac{2b}{D^-}\|g\|_H$, so $(1 - \frac{2b}{D^-})\|g\|_H \le \|s\|_2 \le (1 + \frac{2b}{D^-})\|g\|_H$.
Since $\frac{1}{D^+}\sum_n |f(\lambda_n)|^2 \le \|s\|_2^2 \le \frac{1}{D^-}\sum_n |f(\lambda_n)|^2$, squaring gives~(2).

\emph{Part~(3).} For finitely supported $\alpha \in \ell^2(\Z; \R)$, $\langle \sum_n \alpha_n e^{-2\pi i \lambda_n \xi}, g \rangle_{H_J} = \sum_n \alpha_n (Ag)_n = \langle \alpha, Ag \rangle_{\ell^2}$, so $(A^*\alpha)(\xi) = \sum_n \alpha_n e^{-2\pi i \lambda_n \xi}$ converges in $H_J$ with $\|A^*\| \le \sqrt{B_{\mathrm{fr}}}$.
Set $S := A^* A : H_J \to H_J$; then $A_{\mathrm{fr}} I \le S \le B_{\mathrm{fr}} I$, so $T_0 := I - B_{\mathrm{fr}}^{-1} S$ is self-adjoint with $\|T_0\| \le 1 - A_{\mathrm{fr}}/B_{\mathrm{fr}} < 1$.
The Neumann series $S^{-1} = B_{\mathrm{fr}}^{-1} \sum_{k=0}^\infty T_0^k$ inverts $S$ with $\|S^{-1}\| \le A_{\mathrm{fr}}^{-1}$, and $B := A S^{-1}$ satisfies $A^* B = \mathrm{Id}_{H_J}$ and $\|Bh\|_{\ell^2}^2 = \langle S^{-1} h, h \rangle_{H_J} \le A_{\mathrm{fr}}^{-1}\|h\|_{H_J}^2$.
Finally, for $h \in H_J$, set $(D_0 h)(\xi) := \frac{h(\xi)}{-2\pi i \xi} \in H_J$ (Hermitian since $\overline{-2\pi i \xi} = -2\pi i (-\xi)$) with $\|D_0 h\|_{H_J} \le \frac{1}{2\pi a}\|h\|_{H_J}$.
Setting $R := B \circ D_0$ yields $L(R(h)) = h$ and $\|R\| \le \frac{1}{2\pi a \sqrt{A_{\mathrm{fr}}}} = C_R$.
\end{proof}

\begin{lemma}[Quadratic remainder and Banach contraction in $H_J$]\label{lem:contraction}
Define $q(t) := e^{-it} - 1 + it$ ($t \in \R$) and $Q(\alpha)(\xi) := \sum_{n \in \Z} q(2\pi \xi \alpha_n) e^{-2\pi i \xi \lambda_n}$ ($\xi \in J$, $\alpha \in \ell^2(\Z; \R)$).
Then $Q: \ell^2(\Z; \R) \to C(J) \cap H_J$ satisfies $Q(0) = 0$ and
\[
\|Q(\alpha) - Q(\beta)\|_{H_J} \le K_Q (\|\alpha\|_2 + \|\beta\|_2)\|\alpha - \beta\|_2,
\qquad
K_Q := 2\pi^2 b^2 \sqrt{2(b - a)}.
\]
With $A_{\mathrm{fr}} := D^-/2$, $C_R := \frac{1}{2\pi a \sqrt{D^-/2}}$,
\[
\rho := \min\!\left(\frac{1}{4 K_Q C_R^2},\; \frac{1}{8 D^+ C_R}\right) > 0,
\qquad
C_0 := \max\!\left(1,\; \frac{2K_{\mathrm{fr}}}{D^-},\; \frac{K_{\mathrm{fr}}}{D^+},\; \frac{2\sqrt{2(b-a)}\, K_0}{\rho}\right),
\]
the map $\mathcal{T}(y) := -F - Q(R(y))$ is a $\frac{1}{2}$-contraction on the closed ball $\overline{B}_{H_J}(0, \rho)$ with a unique fixed point $y_*$.
Setting $\alpha := R(y_*) \in \ell^2(\Z; \R)$ yields $\|\alpha\|_\infty \le \|\alpha\|_2 \le \frac{1}{8D^+} < \frac{1}{4D^+}$ and $L(\alpha) + Q(\alpha) = -F$ in $H_J$.
\end{lemma}

\begin{proof}
Since $|q'(u)| = 2|\sin(u/2)| \le |u|$, integrating between $s$ and $t$ gives $|q(t) - q(s)| \le \frac{|t| + |s|}{2}|t - s|$ for all $s, t \in \R$.
By Cauchy--Schwarz, for $\xi \in J$ ($|\xi| \le b$),
\[
\sum_{n \in \Z} |q(2\pi \xi \alpha_n) - q(2\pi \xi \beta_n)| \le 2\pi^2 b^2 (\|\alpha\|_2 + \|\beta\|_2)\|\alpha - \beta\|_2,
\]
establishing uniform convergence on $J$, $Q(\alpha) \in C(J) \cap H_J$, $Q(0) = 0$, and the Lipschitz estimate.
For our choice of $\rho$ and $C_0$, Lemma~\ref{lem:poisson} gives $\|F\|_{H_J} \le \rho/2$, and on $\overline{B}_{H_J}(0, \rho)$ we have $\|\mathcal{T}(y) - \mathcal{T}(z)\|_{H_J} \le K_Q (2 C_R \rho) C_R \|y - z\|_{H_J} \le \frac{1}{2}\|y - z\|_{H_J}$ and $\|\mathcal{T}(y)\|_{H_J} \le \rho$.
Banach's fixed-point theorem yields a unique $y_* \in \overline{B}_{H_J}(0, \rho)$ with $\alpha := R(y_*)$ satisfying $\|\alpha\|_\infty \le \|\alpha\|_2 \le C_R \rho \le \frac{1}{8D^+}$ and $L(\alpha) + Q(\alpha) = -F$ in $H_J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1} and Corollary~\ref{cor:1.1}]
Set $\Lambda := \{\lambda_n + \alpha_n : n \in \Z\}$ from Lemmas~\ref{lem:diffeo}--\ref{lem:contraction}.
Uniform discreteness and the exact density spectra $\ABeur(\Lambda) = [D^-, D^+]$, $\Asym(\Lambda) = [d_-, d_+]$ follow immediately from Lemma~\ref{lem:diffeo}(4) since $\|\alpha\|_\infty \le \frac{1}{8D^+} < \frac{1}{4D^+}$.

To verify $\widehat{\delta_\Lambda}|_{J^\circ} = 0$, fix $\varphi \in C_c^\infty(J^\circ)$.
By the Mean Value Theorem,
\[
\bigl|\widehat{\varphi}(\lambda_n + \alpha_n) - \widehat{\varphi}(\lambda_n)\bigr|
\le |\alpha_n| \sup_{|y - \lambda_n| \le 1/(4D^+)} |\widehat{\varphi}'(y)|
= O\bigl((1 + |n|)^{-2}\bigr)
\]
because $\widehat{\varphi}' \in \Sc(\R)$ and $|\lambda_n| \ge |n|/D^+$; thus $\sum_{n \in \Z} (\widehat{\varphi}(\lambda_n + \alpha_n) - \widehat{\varphi}(\lambda_n))$ converges absolutely.
Setting $\alpha^{(N)}_n := \alpha_n \one_{|n| \le N}$, we have $\alpha^{(N)} \to \alpha$ in $\ell^2(\Z; \R)$ and
\[
\sum_{|n| \le N} \bigl(\widehat{\varphi}(\lambda_n + \alpha_n) - \widehat{\varphi}(\lambda_n)\bigr)
= \int_J \varphi(\xi)\bigl(L(\alpha^{(N)})(\xi) + Q(\alpha^{(N)})(\xi)\bigr)\,d\xi.
\]
By continuity of $L$ and $Q$ into $H_J$, as $N \to \infty$ the right-hand side converges to $\int_J \varphi(\xi)(L(\alpha) + Q(\alpha))\,d\xi = -\int_J \varphi(\xi) F(\xi)\,d\xi = -\langle \widehat{\delta_{\Lambda_0}}, \varphi \rangle$ (Lemma~\ref{lem:poisson}), giving $\langle \widehat{\delta_\Lambda}, \varphi \rangle = 0$.

Finally, pick any nonzero nonnegative $\chi \in C_c^\infty((a, b))$ and define $\widehat{f}(\xi) := \chi(\xi) + \chi(-\xi) \in C_c^\infty(J^\circ)$, so $f(x) := 2\int_a^b \chi(\xi)\cos(2\pi x \xi)\,d\xi \in \Sc(\R)$ is real, even, and nonzero ($f(0) > 0$).
By~\eqref{eq:centered-tail}, $\sum_{\lambda \in \Lambda} f(x - \lambda)$ converges absolutely at every $x \in \R$ and uniformly on compacta, with global centered tail decay.
For every $x \in \R$, $\varphi_x(\xi) := \widehat{f}(\xi) e^{2\pi i x \xi} \in C_c^\infty(J^\circ)$ satisfies $\widehat{\varphi_x}(\lambda) = f(x - \lambda)$, whence $\sum_{\lambda \in \Lambda} f(x - \lambda) = \langle \widehat{\delta_\Lambda}, \varphi_x \rangle = 0$.
This proves Theorem~\ref{thm:1}; choosing $D^- < D^+$ and $d_- = d_+ = d \in [D^-, D^+]$ yields Corollary~\ref{cor:1.1}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:1.2}]
We include the short self-contained proof of~\cite[Theorem~1.1]{KL21} (from~\cite[Lemma~2.3]{KL96}) to keep the deduction of Lev's theorem completely elementary.
Suppose $\Lambda \subset \R$ has bounded density $M := M(\Lambda)$ and $g + \Lambda = w$ a.e.\ for some $g \in L^1(\R)$ and $w \neq 0$.
Fix $\varepsilon > 0$ and pick $L > 0$ with $\int_{|u| > L} |g(u)|\,du < \varepsilon$.
Any closed interval $[x-u, x+R-u]$ of length $R > 0$ is covered by at most $R + 2$ half-open unit intervals, hence contains at most $M(R + 2)$ points of $\Lambda$.
For every $x \in \R$ and $R > 2L$, Tonelli's theorem gives $\int_x^{x+R} \sum_{\lambda \in \Lambda} |g(t - \lambda)|\,dt = \int_{\R} |g(u)|\,\#(\Lambda \cap [x-u, x+R-u])\,du \le M(R+2)\|g\|_1 < \infty$, so Fubini yields
\[
w R - \#(\Lambda \cap [x, x+R)) \int_{\R} g
= \sum_{\lambda \in [x, x+R)} \left(\int_{x-\lambda}^{x+R-\lambda} g - \int_{\R} g\right)
+ \sum_{\lambda \notin [x, x+R)} \int_{x-\lambda}^{x+R-\lambda} g.
\]
Splitting into interior points $\lambda \in [x+L, x+R-L)$ (at most $M(R+2)$ points, each contributing at most $\varepsilon$), boundary collars $\lambda \in [x-L, x+L) \cup [x+R-L, x+R+L]$ (at most $4M(L+2)$ points, each contributing at most $\|g\|_1$), and far exterior points $\lambda \notin [x-L, x+R+L]$ (where $u \in [x-\lambda, x+R-\lambda]$ forces $|u| > L$ and $\lambda \in [x-u, x+R-u]$, contributing at most $M(R+2)\varepsilon$ by Tonelli), and dividing by $R$, gives
\[
\sup_{x \in \R} \left|w - \frac{\#(\Lambda \cap [x, x+R))}{R}\int_{\R} g\right|
\le 2M\left(1 + \frac{2}{R}\right)\varepsilon + \frac{4M(L+2)\|g\|_1}{R}.
\]
Letting $R \to \infty$ and then $\varepsilon \to 0^+$ forces $\int_{\R} g \neq 0$ and uniform density $D(\Lambda) = w / \int_{\R} g$, contradicting $D^-(\Lambda) < D^+(\Lambda)$ in Theorem~\ref{thm:1}.
\end{proof}

\section{Sharp spectral-gap lower density bound and lattice rigidity}\label{sec:thm2}

We first isolate a short scaling and bounded-discrepancy lemma used in both Theorem~\ref{thm:2}(2) and Theorem~\ref{thm:3}(1).
It weakens the hypothesis of~\cite[Lemma~3.2]{KL21} (which assumed $\widehat{\delta_\Lambda} = c\delta_0$ on $(-a, a)$) to isolated support at the origin while upgrading the conclusion from uniform density to uniformly bounded $O(1)$ discrepancy.

\begin{lemma}[Isolated origin support implies pure Dirac mass and $O(1)$ discrepancy]\label{lem:isolated-origin}
Let $\Lambda \subset \R$ be nonempty of bounded density $M := M(\Lambda) < \infty$, and suppose $\supp(\widehat{\delta_\Lambda}) \cap (-\eta, \eta) \subseteq \{0\}$ for some $\eta > 0$.
Then there exists $c_0 > 0$ such that $\widehat{\delta_\Lambda}|_{(-\eta, \eta)} = c_0 \delta_0$.
Consequently, $\Lambda$ has uniform density $D(\Lambda) = c_0$ with uniformly bounded discrepancy
\[
\sup_{x \in \R,\; R > 0} \bigl|\#(\Lambda \cap [x, x+R)) - c_0 R\bigr| \;<\; \infty,
\]
and admits a nonzero-level Schwartz tiling $\theta + \Lambda = c_0$.
\end{lemma}

\begin{proof}
By the structure theorem for distributions supported at a single point, we may write $\widehat{\delta_\Lambda}|_{(-\eta, \eta)} = \sum_{j=0}^N c_j \delta_0^{(j)}$ for some $N \ge 0$ and $c_j \in \C$.
For any $\rho \in C_c^\infty((-\eta, \eta))$ and $r \ge 1$, put $\rho_r(\xi) := \rho(r\xi) \in C_c^\infty((-\eta, \eta))$, so $\widehat{\rho_r}(x) = r^{-1}\widehat{\rho}(x/r)$.
As $r \to +\infty$,
\begin{align*}
\left|\sum_{j=0}^N (-1)^j c_j r^j \rho^{(j)}(0)\right|
&= \bigl|\langle \widehat{\delta_\Lambda}, \rho_r \rangle\bigr|
= \left|\frac{1}{r}\sum_{\lambda \in \Lambda} \widehat{\rho}(\lambda/r)\right| \\
&\le \frac{M}{r}\sum_{k \in \Z} \sup_{t \in [k/r, (k+1)/r]} |\widehat{\rho}(t)|
\longrightarrow M \int_{\R} |\widehat{\rho}(t)|\,dt < \infty,
\end{align*}
by Dominated Convergence.
Choosing $\rho \in C_c^\infty((-\eta, \eta))$ with prescribed derivatives $\rho^{(m)}(0) = \delta_{m, j}$ ($0 \le m \le N$) forces $c_1 = \dots = c_N = 0$, hence $\widehat{\delta_\Lambda}|_{(-\eta, \eta)} = c_0 \delta_0$.

Now pick $h \in C_c^\infty((-\eta/2, \eta/2))$ with $\|h\|_2 = 1$ and put $\theta(x) := |\widehat{h}(x)|^2 \in \Sc(\R)$.
Then $\theta \ge 0$, $\supp(\widehat{\theta}) \subset (-\eta, \eta)$, $\int_{\R} \theta = \widehat{\theta}(0) = 1$, and $\int_{\R} |t|\theta(t)\,dt < \infty$.
For every $u \in \R$, $\varphi_u(\xi) := \widehat{\theta}(\xi) e^{2\pi i u \xi} \in C_c^\infty((-\eta, \eta))$ satisfies $\widehat{\varphi_u}(\lambda) = \theta(u - \lambda)$, whence $\sum_{\lambda \in \Lambda} \theta(u - \lambda) = \langle \widehat{\delta_\Lambda}, \varphi_u \rangle = c_0$ (with $c_0 > 0$ since $\Lambda \neq \emptyset$ and $\theta \ge 0$ is nonzero).
Integrating over $u \in I := [x, x+R)$ ($x \in \R, R > 0$) by Tonelli gives $c_0 R = \sum_{\lambda \in \Lambda} \int_{x-\lambda}^{x+R-\lambda} \theta(t)\,dt$, so
\[
\bigl|\#(\Lambda \cap I) - c_0 R\bigr|
\le \sum_{\lambda \in \Lambda \cap I} \int_{\R \setminus [x-\lambda, x+R-\lambda]} \theta(t)\,dt
+ \sum_{\lambda \in \Lambda \setminus I} \int_{x-\lambda}^{x+R-\lambda} \theta(t)\,dt.
\]
Partitioning both sums by $k := \lfloor \dist(\lambda, \partial I) \rfloor \in \Z_{\ge 0}$, each shell $[k, k+1)$ on either side of $\{x, x+R\}$ holds at most $4M$ points in total, each contributing at most $\int_{|t| \ge k} \theta(t)\,dt$:
\[
\bigl|\#(\Lambda \cap [x, x+R)) - c_0 R\bigr|
\le 4M \sum_{k=0}^\infty \int_{|t| \ge k} \theta(t)\,dt
= 4M \int_{\R} (\lfloor |t| \rfloor + 1)\theta(t)\,dt
\le 4M\left(1 + \int_{\R} |t|\theta(t)\,dt\right).
\]
Dividing by $R \to \infty$ gives uniform density $D(\Lambda) = c_0 > 0$ with $O(1)$ discrepancy.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:2}(1): universal spectral-gap lower density bound}{Proof of Theorem 2(1): universal spectral-gap lower density bound}}

Figure~\ref{fig:thm2-phase} displays the exact spectral-gap phase diagram in the normalized $(a/D^-, (b-a)/D^-)$ plane, showing the universal ceiling, the zero-adjacent rigidity point, the shifted-gap periodic family, the Landau linearization barrier, and the exact sawtooth of right triangles realized by Theorem~\ref{thm:1}.

\begin{figure}[ht]
\centering
\resizebox{0.96\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, x=1.10cm, y=1.08cm, font=\small]
  \definecolor{newGreen}{RGB}{36,134,68}
  \definecolor{failRed}{RGB}{198,52,52}
  \definecolor{failRedFill}{RGB}{246,192,192}
  \definecolor{openGray}{RGB}{238,240,242}
  \definecolor{slateFill}{RGB}{216,222,230}
  \definecolor{inkGray}{RGB}{82,88,96}
  \definecolor{indigoAccent}{RGB}{52,66,162}

  \fill[slateFill] (0.0, 5.20) rectangle (12.0, 6.54);
  \fill[pattern=north west lines, pattern color=black!45] (0.0, 5.20) rectangle (12.0, 6.54);
  \draw[black!65, line width=0.7pt] (0.0, 5.20) rectangle (12.0, 6.54);
  \fill[white, fill opacity=0.94, rounded corners=2pt] (0.55, 5.62) rectangle (8.35, 6.44);
  \node[font=\small\bfseries, text=black!88] at (4.45, 6.20) {FORBIDDEN REGION: $b - a > D^-(\Lambda)$};
  \node[font=\scriptsize, text=black!78] at (4.45, 5.80) {No nonempty bounded-density $\Lambda \subset \R$ exists (Theorem~\ref{thm:2}(1))};

  \fill[openGray] (0.0, 2.60) rectangle (12.0, 5.20);
  \node[align=center, font=\scriptsize, text=inkGray] at (6.00, 3.55) {\textbf{? Open Question 1 ($a > 0$):}\\Do non-uniform-density sets ($D^- < D^+$) exist with $D^-/2 \le b - a \le D^-$?};

  \fill[openGray!60] (0.0, 0.0) rectangle (12.0, 2.60);

  \fill[failRedFill] (0.0, 0.0) -- (4.0, 0.0) -- (0.0, 2.60) -- cycle;
  \fill[pattern=north east lines, pattern color=failRed!55!black] (0.0, 0.0) -- (4.0, 0.0) -- (0.0, 2.60) -- cycle;
  \draw[failRed!85!black, dashed, line width=0.95pt] (0.0, 2.60) -- (4.0, 0.0)
    node[pos=0.64, sloped, above, font=\tiny, text=failRed!75!black] {$b = \tfrac{1}{2}D^-$};

  \fill[failRedFill] (4.0, 0.0) -- (8.0, 0.0) -- (4.0, 2.60) -- cycle;
  \fill[pattern=north east lines, pattern color=failRed!55!black] (4.0, 0.0) -- (8.0, 0.0) -- (4.0, 2.60) -- cycle;
  \draw[failRed!85!black, dashed, line width=0.95pt] (4.0, 0.0) -- (4.0, 2.60) -- (8.0, 0.0)
    node[pos=0.64, sloped, above, font=\tiny, text=failRed!75!black] {$b = D^-$};

  \fill[failRedFill] (8.0, 0.0) -- (12.0, 0.0) -- (8.0, 2.60) -- cycle;
  \fill[pattern=north east lines, pattern color=failRed!55!black] (8.0, 0.0) -- (12.0, 0.0) -- (8.0, 2.60) -- cycle;
  \draw[failRed!85!black, dashed, line width=0.95pt] (8.0, 0.0) -- (8.0, 2.60) -- (12.0, 0.0)
    node[pos=0.64, sloped, above, font=\tiny, text=failRed!75!black] {$b = \tfrac{3}{2}D^-$};

  \node[fill=white, fill opacity=0.93, text opacity=1, rounded corners=1.5pt, inner sep=1.8pt, font=\scriptsize, align=center, text=failRed!75!black] at (1.16, 0.68) {\textbf{Thm.~\ref{thm:1}}\\window~(I)\\$m=0$};
  \node[fill=white, fill opacity=0.93, text opacity=1, rounded corners=1.5pt, inner sep=1.8pt, font=\scriptsize, align=center, text=failRed!75!black] at (5.16, 0.68) {\textbf{Thm.~\ref{thm:1}}\\window~(II)\\$m=0$};
  \node[fill=white, fill opacity=0.93, text opacity=1, rounded corners=1.5pt, inner sep=1.8pt, font=\scriptsize, align=center, text=failRed!75!black] at (9.16, 0.68) {\textbf{Thm.~\ref{thm:1}}\\window~(I)\\$m=1$};

  \node[font=\tiny, align=center, text=inkGray] at (2.82, 2.10) {\textbf{? open}\\straddles $\tfrac{1}{2}D^-$};
  \node[font=\tiny, align=center, text=inkGray] at (6.82, 2.10) {\textbf{? open}\\straddles $D^-$};
  \node[font=\tiny, align=center, text=inkGray] at (10.82, 2.10) {\textbf{? open}\\straddles $\tfrac{3}{2}D^-$};

  \draw[newGreen!85!black, line width=2.8pt] (0.0, 0.0) -- (0.0, 5.20);
  \node[rotate=90, anchor=south, font=\scriptsize\bfseries, text=newGreen!65!black] at (-0.78, 2.60) {Zero-adjacent ($a=0$): uniform density + $O(1)$ (Lem.~\ref{lem:isolated-origin})};

  \draw[black!85, line width=2.0pt] (0.0, 5.20) -- (12.0, 5.20);
  \node[anchor=south east, font=\scriptsize\bfseries, text=black!85, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.4pt, rounded corners=1pt] at (11.88, 5.36) {Sharp ceiling $1$ (Thm.~\ref{thm:2}(1))};

  \draw[failRed!85!black, dashed, line width=1.15pt] (0.0, 2.60) -- (12.0, 2.60);
  \node[anchor=south east, font=\scriptsize\bfseries, text=failRed!75!black, fill=openGray, inner sep=1.2pt] at (11.88, 2.68) {Landau barrier $\tfrac{1}{2}$ (open sawtooth, limit $D^+ \!\downarrow D^-$)};

  \draw[->, line width=0.9pt] (0.0, 0.0) -- (12.55, 0.0) node[right, font=\scriptsize] {$a / D^-(\Lambda)$};
  \draw[->, line width=0.9pt] (0.0, 0.0) -- (0.0, 6.85) node[above, font=\scriptsize] {$(b - a) / D^-(\Lambda)$};

  \foreach \x/\lbl in {0.0/$0$, 4.0/$\tfrac{1}{2}$, 8.0/$1$, 12.0/$\tfrac{3}{2}$} {
    \draw[black!80] (\x, -0.10) -- (\x, 0.10);
    \node[anchor=north, font=\scriptsize] at (\x, -0.14) {\lbl};
  }
  \draw[black!80] (-0.10, 2.60) -- (0.10, 2.60);
  \node[anchor=east, font=\scriptsize] at (-0.16, 2.60) {$\tfrac{1}{2}$};
  \draw[black!80] (-0.10, 5.20) -- (0.10, 5.20);
  \node[anchor=east, font=\scriptsize] at (-0.22, 5.20) {$1$};

  \node[star, star points=5, star point ratio=2.1, fill=newGreen, draw=black, line width=0.7pt, inner sep=2.2pt] at (0.0, 5.20) {};
  \draw[->, line width=0.8pt, black] (0.72, 4.42) -- (0.20, 5.08);
  \node[fill=white, draw=newGreen!80!black, line width=0.85pt, rounded corners=2pt, inner sep=2.4pt, font=\scriptsize, align=left, anchor=west] at (0.76, 4.35) {\textbf{Thm.~\ref{thm:2}(2) Rigidity:} $a=0, D^-=b$\\$\implies$ single lattice $\lambda_0 + b^{-1}\Z$};

  \node[diamond, fill=indigoAccent, draw=black, line width=0.7pt, inner sep=2.0pt] at (4.0, 5.20) {};
  \node[diamond, fill=indigoAccent, draw=black, line width=0.7pt, inner sep=2.0pt] at (8.0, 5.20) {};
  \draw[->, line width=0.8pt, black] (6.80, 4.78) -- (4.20, 5.14);
  \draw[->, line width=0.8pt, black] (8.00, 4.78) -- (8.00, 5.04);
  \node[fill=white, draw=indigoAccent, line width=0.7pt, rounded corners=2pt, inner sep=2.4pt, font=\scriptsize, align=left, anchor=west] at (6.50, 4.35) {\textbf{Rem.~\ref{rem:shifted-nonlattice} ($a > 0$):} non-lattice periodic\\$\Z \cup (\Z+\frac{1}{2m})$ at $(\frac{m-1}{2}, 1)$ ($m \ge 2$)};
\end{tikzpicture}%
}
\caption{Normalized spectral-gap phase diagram in the $(a/D^-, (b-a)/D^-)$ plane for a nonempty bounded-density set $\Lambda \subset \R$ with $\widehat{\delta_\Lambda}|_{(a,b)} = 0$ ($a \ge 0$). Matching Figure~\ref{fig:before-after}, the slate NW-hatched band $(b-a)/D^- > 1$ is forbidden (Theorem~\ref{thm:2}(1)); the bold dark ceiling $(b-a)/D^- = 1$ is attained at the green star $(0, 1)$ solely by translated lattices (Theorem~\ref{thm:2}(2)), whereas shifted gaps $a > 0$ admit periodic non-lattice equality examples (indigo diamonds, Remark~\ref{rem:shifted-nonlattice}) and leave non-uniform density open (Open Questions~1--2). Bold green is reserved for the zero-adjacent axis $a = 0$, where Lemma~\ref{lem:isolated-origin} forces uniform density with $O(1)$ discrepancy. In the limit $D^+ \downarrow D^-$, Theorem~\ref{thm:1} fills the open interiors (dashed borders) of the red NE-hatched sawtooth of right triangles $\frac{k-1}{2} < a/D^-$ and $b/D^- < \frac{k}{2}$ ($k \ge 1$) beneath the Landau barrier $\frac{1}{2}$ (Proposition~\ref{prop:obstructions}(1)), separated by open gray triangles straddling the half-integer aliasing walls $\frac{k}{2} D^-$ (Proposition~\ref{prop:obstructions}(2)).}
\label{fig:thm2-phase}
\end{figure}

Set $\alpha := D^-(\Lambda)$.
By Kolountzakis and Lev~\cite[Theorem~1.3]{KL21}, $\Lambda$ is relatively dense, so $\alpha > 0$.
Assume for contradiction that $b - a > \alpha$.
Define the fixed parameters (independent of the block-count parameter $C$ chosen later):
\[
\varepsilon := \frac{b - a - \alpha}{10} > 0,
\qquad D := \alpha + 2\varepsilon,
\qquad c := \frac{a + b}{2},
\qquad \eta_0 := \min\!\left(\frac{1}{8(|c| + 1)},\; \frac{1}{4D}\right) > 0.
\]
Notice $\frac{D}{2} + \frac{3}{2}\varepsilon = \frac{\alpha + 5\varepsilon}{2} < \frac{b - a}{2}$, so $\bigl[c - \frac{D}{2} - \frac{3}{2}\varepsilon,\; c + \frac{D}{2} + \frac{3}{2}\varepsilon\bigr] \subset (a, b)$.

To construct a finite bandlimited annihilator concentrated around a point of $\Lambda$ without assuming uniform separation, we first extract an arbitrarily long block on which every half-open subinterval of length $L$ has point count bounded above by $(\alpha + \varepsilon) L$.

\begin{lemma}[Uniform-density block extraction at arbitrary ratio $C$]\label{lem:block-extraction}
Under the hypotheses and notation above, for every integer $C \ge 10$ and every threshold $L_{\min} \ge 1$, there exist an integer $L \ge \max(L_{\min}, \lceil 1/\varepsilon \rceil, \lceil 1/D \rceil)$ and a half-open interval $J_0 = [y, y + CL)$ of length $CL$ such that every half-open subinterval $S = [s, s + L) \subset J_0$ satisfies $\frac{\alpha}{2} L \le \#(\Lambda \cap S) \le (\alpha + \varepsilon) L$ (in particular, $\#(\Lambda \cap S) \ge 1$).
\end{lemma}

The pigeonhole proof of Lemma~\ref{lem:block-extraction} is given in Appendix~\ref{app:block-sine}.

\begin{proof}[Proof of Theorem~\ref{thm:2}(1)]
Let $C \ge 14$ be an even integer (to be chosen large below, independently of $L$) and let $L_{\min}(C) \ge 1$ be chosen below (depending only on $C$ and the fixed parameters $M, \alpha, \varepsilon, c$).
Apply Lemma~\ref{lem:block-extraction} to obtain $L \ge L_{\min}(C)$ and $J_0 = [y, y + CL)$.
Pick $\lambda_0 \in \Lambda \cap [y + (\frac{C}{2} - \frac{1}{2})L,\; y + (\frac{C}{2} + \frac{1}{2})L)$ (nonempty by Lemma~\ref{lem:block-extraction}).
Replacing $\Lambda$ by $\Lambda - \lambda_0$ preserves $D^-(\Lambda)$, $M$, and $\widehat{\delta_\Lambda}|_{(a, b)} = 0$, places $0 \in \Lambda$, and ensures
\[
I_* := [-C_1 L,\; C_1 L) \subset J_0 - \lambda_0,
\qquad C_1 := \frac{C}{2} - 1 \in \Z_{\ge 6},
\]
where every half-open subinterval $S = [s, s + L) \subset I_*$ satisfies $\#(\Lambda \cap S) \le (\alpha + \varepsilon) L$.

Partition $I_* \setminus [-\eta_0, \eta_0]$ into $2C_1$ pairwise disjoint blocks: $B_0^+ := (\eta_0, L)$, $B_0^- := [-L, -\eta_0)$, and $B_m := [mL, (m+1)L)$ for $1 \le m \le C_1 - 1$ and for $-C_1 \le m \le -2$.
Put $\Lambda_* := (\Lambda \cap I_*) \setminus [-\eta_0, \eta_0]$ and $\Gamma_0 := \frac{1}{D}\Z$.
Define an injective matching $\iota : \Lambda_* \hookrightarrow \Gamma_0 \setminus \{0\}$ block by block:
\begin{itemize}
\item on $B_0^+$, enumerate $\Lambda \cap (\eta_0, L)$ as $\eta_0 < \lambda_1 < \dots < \lambda_{K_+} < L$ and set $\iota(\lambda_j) := j/D$ (since $K_+ \le (\alpha + \varepsilon) L$ and $D = \alpha + 2\varepsilon$, we have $K_+/D < L$, so $\iota(\Lambda \cap B_0^+) \subset (0, L)$);
\item on $B_0^-$, enumerate $\Lambda \cap [-L, -\eta_0)$ as $-\eta_0 > \lambda_{-1} > \dots > \lambda_{-K_-} \ge -L$ and set $\iota(\lambda_{-j}) := -j/D \in (-L, 0)$;
\item on each $B_m$ ($1 \le m \le C_1 - 1$ or $-C_1 \le m \le -2$), $\#(\Lambda \cap B_m) \le (\alpha + \varepsilon) L \le DL - 1 \le \#(\Gamma_0 \cap B_m)$ (since $L \ge 1/\varepsilon$), so choose any injection $\iota : \Lambda \cap B_m \hookrightarrow \Gamma_0 \cap B_m$.
\end{itemize}
Then $\iota$ maps injectively into $(\Gamma_0 \cap [-C_1 L, C_1 L)) \setminus \{0\}$, preserves signs ($\lambda \iota(\lambda) > 0$ with $|\iota(\lambda)| \ge 1/D > \eta_0$), and satisfies $|\lambda - \iota(\lambda)| \le L$ for all $\lambda \in \Lambda_*$.

Define the finite sine-quotient
\[
\widetilde{F}(z) := \frac{\sin(\pi D z)}{\pi D z} \cdot \prod_{\lambda \in \Lambda_*} \frac{z - \lambda}{z - \iota(\lambda)}.
\]
Since $\Lambda_*$ is finite and every pole $\iota(\lambda) \in \Gamma_0 \setminus \{0\}$ cancels a simple zero of $\sin(\pi D z)$, $\widetilde{F}$ is entire of exponential type $\pi D$ with $|\widetilde{F}(x)| = O(1/|x|)$ on $\R$; hence $\widetilde{F} \in L^2(\R)$ and $\supp(\widehat{\widetilde{F}}) \subseteq [-D/2, D/2]$ by the Paley--Wiener theorem.
Moreover, $\widetilde{F}(x) > 0$ for all $x \in [-\eta_0, \eta_0]$ (since $\pi D \eta_0 \le \pi/4$ and each factor $(x - \lambda)/(x - \iota(\lambda))$ is positive by sign preservation), while $\widetilde{F}(\lambda) = 0$ for every $\lambda \in \Lambda_*$.
As verified by elementary product bounds in Appendix~\ref{app:block-sine}, there exist constants $\kappa_0 > 0$, $A_1 \ge 0$, and $A_2 > 0$ depending only on $M, \alpha, \varepsilon, c$ (independent of $C$ and $L$) such that
\begin{align}
\widetilde{F}(0) &\ge \kappa_0^{4M} \exp\bigl(-A_1 L - 2(\alpha + \varepsilon) L \log C_1\bigr), \label{eq:Ftilde-lower} \\
|\widetilde{F}(x)| &\le 4 \exp\bigl(A_2 L + 2(\alpha + \varepsilon) L \log(2C_1 + 1)\bigr) \qquad (\forall |x| \ge C_1 L). \label{eq:Ftilde-upper}
\end{align}

To control the exterior tail $|x| \ge C_1 L$ exponentially in $C_1 L$, observe that $C_1 \ge 6$ and $L \ge 1/\varepsilon$ imply $\frac{\pi\varepsilon}{e} C_1 L \ge \frac{6\pi}{e} > 6$, so the unique even integer $K$ with $\frac{\pi\varepsilon}{e} C_1 L - 2 < K \le \frac{\pi\varepsilon}{e} C_1 L$ satisfies $K \ge 4$.
Set $\psi(x) := \bigl(\frac{\sin(\frac{\pi\varepsilon}{K} x)}{\frac{\pi\varepsilon}{K} x}\bigr)^K$.
Then $\psi \ge 0$, $\psi(0) = 1$, $\supp(\widehat{\psi}) = [-\varepsilon/2, \varepsilon/2]$, and for $|x| \ge C_1 L$ (using $\frac{K}{\pi\varepsilon C_1 L} \le e^{-1}$, $K > \frac{\pi\varepsilon}{e} C_1 L - 2$, and $K \ge 4$),
\[
|\psi(x)| \le \left(\frac{K}{\pi\varepsilon C_1 L}\right)^K \left(\frac{C_1 L}{|x|}\right)^K
\le e^{2 - \frac{\pi\varepsilon}{e} C_1 L} \left(\frac{C_1 L}{|x|}\right)^2.
\]
Fix a nonzero nonnegative even $\rho \in C_c^\infty((-\varepsilon/2, \varepsilon/2))$ with $\int_{\R} \rho = 1$, and put $\chi(x) := |\widehat{\rho}(x)|^2 \in \Sc(\R)$; then $0 \le \chi \le 1$, $\chi(0) = 1$, and $\supp(\widehat{\chi}) \subseteq (-\varepsilon, \varepsilon)$.
Define
\[
g(x) := e^{-2\pi i c x}\, \widetilde{F}(x)\, \psi(x)\, \chi(x).
\]
Because $\widetilde{F}\psi \in L^1(\R) \cap L^2(\R)$ has $\supp(\widehat{\widetilde{F}\psi}) \subseteq [-\frac{D}{2} - \frac{\varepsilon}{2}, \frac{D}{2} + \frac{\varepsilon}{2}]$ and $\widehat{\chi} \in C_c^\infty((-\varepsilon, \varepsilon))$, the convolution $\widehat{\widetilde{F}\psi} * \widehat{\chi}$ belongs to $C_c^\infty(\R)$ and is supported in $[-\frac{D}{2} - \frac{3}{2}\varepsilon, \frac{D}{2} + \frac{3}{2}\varepsilon]$.
Hence $g \in \Sc(\R)$ and $\varphi(\xi) := \widehat{g}(-\xi)$ belongs to $C_c^\infty(\R)$ with support in $[c - \frac{D}{2} - \frac{3}{2}\varepsilon, c + \frac{D}{2} + \frac{3}{2}\varepsilon] \subset (a, b)$, and satisfies $\widehat{\varphi} = g$.

Since $\widehat{\delta_\Lambda} = 0$ on $(a, b)$, we have $0 = \langle \widehat{\delta_\Lambda}, \varphi \rangle = \sum_{\lambda \in \Lambda} g(\lambda)$.
On $\Lambda \cap [-\eta_0, \eta_0]$, every term has $\widetilde{F}(\lambda) > 0$, $\psi(\lambda) \ge 0$, $\chi(\lambda) \ge 0$, and $\Re(e^{-2\pi i c \lambda}) = \cos(2\pi c \lambda) \ge \cos(\pi/4) > 0$, while $\lambda = 0 \in \Lambda$ contributes $\widetilde{F}(0)$; on $\Lambda_*$, $g(\lambda) = 0$.
On $\Lambda \setminus I_*$ ($|\lambda| \ge C_1 L$), partitioning $[C_1 L, \infty)$ and $(-\infty, -C_1 L]$ into unit intervals (with $\sum_{m=0}^\infty \bigl(\frac{C_1 L}{C_1 L + m}\bigr)^2 \le 1 + \int_0^\infty \bigl(\frac{C_1 L}{C_1 L + u}\bigr)^2 du = 1 + C_1 L \le 2 C_1 L$ on each half-line) gives $\sum_{|\lambda| \ge C_1 L} (C_1 L / |\lambda|)^2 \le 4 M C_1 L$.
Combining this with~\eqref{eq:Ftilde-lower} and~\eqref{eq:Ftilde-upper} gives
\[
\frac{\sum_{\lambda \in \Lambda \setminus I_*} |g(\lambda)|}{\widetilde{F}(0)}
\le \frac{16 M e^2 C_1 L}{\kappa_0^{4M}}
\exp\!\Bigl(\Bigl[A_1 + A_2 + 2(\alpha + \varepsilon)\log\bigl(C_1(2C_1 + 1)\bigr) - \frac{\pi\varepsilon}{e} C_1\Bigr] L\Bigr).
\]
Choose first an even integer $C \ge 14$ ($C_1 = C/2 - 1 \ge 6$) large enough that the bracketed coefficient of $L$ is $\le -1$, and then choose $L_{\min}(C) \ge 1$ large enough that $\frac{16 M e^2 C_1 L}{\kappa_0^{4M}} e^{-L} \le \frac{1}{2}$ for all $L \ge L_{\min}(C)$.
Then $\Re\bigl(\sum_{\lambda \in \Lambda} g(\lambda)\bigr) \ge \widetilde{F}(0) - \frac{1}{2}\widetilde{F}(0) > 0$, contradicting $\sum_{\lambda \in \Lambda} g(\lambda) = 0$.
Thus $D^-(\Lambda) \ge b - a$.
\end{proof}

\begin{remark}[Positive weighted discrete measures]\label{rem:weighted}
The proof of Theorem~\ref{thm:2}(1) extends verbatim to any positive discrete measure $\mu = \sum_{\lambda \in \Lambda} w_\lambda \delta_\lambda$ with $\widehat{\mu} = 0$ on $(a, b)$ whose support $\Lambda \neq \emptyset$ has bounded density $M(\Lambda) < \infty$ and whose weights satisfy $0 < w_{\min} \le w_\lambda \le w_{\max} < \infty$, yielding $D^-(\Lambda) \ge b - a$ (multiplying the exterior tail ratio by $w_{\max}/w_{\min}$).
Relative density $D^-(\Lambda) > 0$ holds by the identical argument of~\cite[Theorem~1.3]{KL21}: anchoring an atom at the endpoint of arbitrarily long empty intervals (and reflecting if $\Lambda$ is bounded above) produces a vague limit measure $\mu_\infty \ge 0$ of bounded translation norm supported on $[0, \infty)$ with atom $\mu_\infty(\{0\}) \ge w_{\min} > 0$ and $\widehat{\mu_\infty}|_{(a, b)} = 0$; taking a double primitive of its Fourier--Laplace transform $F(z) = \int_0^\infty e^{2\pi i z t}\,d\mu_\infty(t)$ on a half-disk adjacent to $(-b, -a)$ (or applying distributional Schwarz reflection across $(-b, -a)$) yields a contradiction to Hardy-space boundary uniqueness~\cite[Chapter~II]{Gar07}.
\end{remark}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:2}(2): deterministic zero-adjacent lattice rigidity}{Proof of Theorem 2(2): deterministic zero-adjacent lattice rigidity}}

\begin{proof}[Proof of Theorem~\ref{thm:2}(2)]
Suppose $\Lambda \subset \R$ is nonempty of bounded density, $\widehat{\delta_\Lambda} = 0$ on $(0, b)$ (hence also on $(-b, 0)$ since $\delta_\Lambda$ is real), and $D^-(\Lambda) = b$.
Then $\supp(\widehat{\delta_\Lambda}) \cap (-b, b) \subseteq \{0\}$, so Lemma~\ref{lem:isolated-origin} yields $c_0 > 0$ with $\widehat{\delta_\Lambda}|_{(-b, b)} = c_0 \delta_0$ and uniform density $D(\Lambda) = c_0$.
Since $D^-(\Lambda) = b$, we have $c_0 = b$, i.e., $\widehat{\delta_\Lambda}|_{(-b, b)} = b\delta_0$.

Fix any $\lambda_0 \in \Lambda$.
Choose a sequence of nonnegative functions $\psi_n \in C_c^\infty((-b/2, b/2))$ converging in $L^1(\R) \cap L^2(\R)$ to $\one_{[-b/2, b/2]}$, and define $h_n \in \Sc(\R)$ by $\widehat{h_n} := \psi_n * \widetilde{\psi_n} \in C_c^\infty((-b, b))$, where $\widetilde{\psi_n}(\xi) := \psi_n(-\xi)$.
Then $h_n(x) = |\widehat{\psi_n}(-x)|^2 \ge 0$ converges uniformly on $\R$ to the Fej\'er kernel $h(x) := b^2 \bigl(\frac{\sin(\pi b x)}{\pi b x}\bigr)^2$, with $h_n(0) = (\int \psi_n)^2 \to b^2$ and $\widehat{h_n}(0) = \int |\psi_n|^2 \to b$.
For each $n$, the test function $\varphi_n(\xi) := \widehat{h_n}(\xi) e^{2\pi i \lambda_0 \xi} \in C_c^\infty((-b, b))$ satisfies $\widehat{\varphi_n}(\lambda) = h_n(\lambda_0 - \lambda)$ and $\varphi_n(0) = \widehat{h_n}(0)$, whence
\[
h_n(0) + \sum_{\lambda \in \Lambda \setminus \{\lambda_0\}} h_n(\lambda_0 - \lambda)
= \sum_{\lambda \in \Lambda} h_n(\lambda_0 - \lambda)
= \langle \widehat{\delta_\Lambda}, \varphi_n \rangle
= b\,\widehat{h_n}(0).
\]
Since every summand is nonnegative, Fatou's lemma gives
\[
0 \le \sum_{\lambda \in \Lambda \setminus \{\lambda_0\}} h(\lambda_0 - \lambda)
\le \liminf_{n \to \infty}\bigl(b\,\widehat{h_n}(0) - h_n(0)\bigr) = b^2 - b^2 = 0.
\]
Hence $h(\lambda_0 - \lambda) = 0$ for every $\lambda \in \Lambda \setminus \{\lambda_0\}$.
Because $\{x \neq 0 : h(x) = 0\} = \frac{1}{b}\Z \setminus \{0\}$, we obtain $\Lambda \subseteq \Gamma := \lambda_0 + \frac{1}{b}\Z$.

Now consider the nonnegative discrete measure $\nu := \delta_\Gamma - \delta_\Lambda \ge 0$ supported on $\Gamma \setminus \Lambda$.
By Poisson summation, $\widehat{\delta_\Gamma} = b \sum_{k \in \Z} e^{-2\pi i \lambda_0 k b} \delta_{kb}$, so $\widehat{\delta_\Gamma}|_{(-b, b)} = b\delta_0 = \widehat{\delta_\Lambda}|_{(-b, b)}$; thus $\widehat{\nu} = 0$ identically on $(-b, b)$ (including at the origin).
Choose any nonzero nonnegative $\rho \in C_c^\infty((-b/2, b/2))$ and set $\theta(x) := |\widehat{\rho}(x)|^2 \in \Sc(\R)$, so $\theta \ge 0$, $\theta(0) = (\int \rho)^2 > 0$, and $\supp(\widehat{\theta}) \subset (-b, b)$.
If there existed any missing point $x_0 \in \Gamma \setminus \Lambda$, testing $\widehat{\nu}$ against $\widehat{\theta}(\xi) e^{2\pi i x_0 \xi} \in C_c^\infty((-b, b))$ would give
\[
0 = \sum_{x \in \Gamma \setminus \Lambda} \theta(x_0 - x) \ge \theta(0) > 0,
\]
a contradiction.
Hence $\Gamma \setminus \Lambda = \emptyset$, i.e., $\Lambda = \lambda_0 + \frac{1}{b}\Z$.
\end{proof}

\begin{remark}[Failure of single-lattice rigidity for shifted gaps $a > 0$]\label{rem:shifted-nonlattice}
The zero-adjacent hypothesis $a = 0$ in Theorem~\ref{thm:2}(2) is essential for single-lattice rigidity.
Indeed, for every integer $m \ge 2$, the periodic non-lattice set $\Lambda_m := \Z \cup (\Z + \frac{1}{2m})$ has uniform density $D(\Lambda_m) = 2$ and alternating gaps $\frac{1}{2m}$ and $1 - \frac{1}{2m}$, while its Fourier transform $\widehat{\delta_{\Lambda_m}} = \sum_{k \in \Z} (1 + e^{-\pi i k / m}) \delta_k$ vanishes at $k = m$ and therefore vanishes on the shifted open interval $(m - 1, m + 1)$ of length $2 = D^-(\Lambda_m)$ (in particular, $\Lambda_2 = \Z \cup (\Z + \frac{1}{4})$ achieves the shifted gap $(1, 3)$).
\end{remark}

\subsection{Linearization and plateau-aliasing obstructions}
Theorem~\ref{thm:1} achieves every spectral-gap width $b - a < D^-/2$ inside the alias-free half-windows~\eqref{eq:half-windows}, whereas Theorem~\ref{thm:2} allows up to $b - a \le D^-$.
The next proposition shows that both restrictions in Theorem~\ref{thm:1}---the half-density barrier $D^-/2$ and the half-integer exclusion walls $\frac{k}{2} D^\pm$---are exact obstructions for real $\ell^2$-perturbation linearizations.

\begin{proposition}[Exact linearization and plateau half-integer aliasing obstructions]\label{prop:obstructions}
Let $0 < a < b$ and $J := [-b, -a] \cup [a, b]$.
\begin{enumerate}
\item \emph{(Landau two-band barrier)} For any bi-infinite uniformly discrete sequence $\Lambda_0 = \{\lambda_n\}_{n \in \Z} \subset \R$, the real-Hermitian synthesis operator $A^* : \ell^2(\Z; \R) \to L^2_{\mathrm{Herm}}(J)$ is surjective if and only if $\Lambda_0$ is a sampling set for the Paley--Wiener space $PW_J$.
By Landau's necessary density theorem~\cite{Lan67}, this requires $D^-(\Lambda_0) \ge |J| = 2(b - a)$, i.e., $b - a \le D^-(\Lambda_0)/2$.
\item \emph{(Plateau half-integer aliasing wall)} If a bounded-density sequence $\Lambda_0 = \phi(\Z)$ contains arbitrarily long constant-slope plateaus of density $D \in \{D^-, D^+\}$ (lengths $L_j \to \infty$) and $\xi_* := \frac{k}{2} D \in (a, b)$ for some integer $k \ge 1$, then $\Lambda_0$ is not a sampling set for $PW_J$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), since $\Lambda_0$ is uniformly discrete, $A : L^2(J) \to \ell^2(\Z)$ is bounded (so surjectivity of $A^*$ is equivalent to boundedness below of $A$). Every $g \in L^2(J)$ decomposes uniquely as $g = g_1 + i g_2$ with $g_1, g_2 \in L^2_{\mathrm{Herm}}(J)$; because $\langle g_1, g_2 \rangle_{L^2(J)} \in \R$, the components $g_1$ and $i g_2$ are orthogonal in the real inner product $\Re\langle\cdot, \cdot\rangle_{L^2(J)}$, giving $\|g\|_2^2 = \|g_1\|_2^2 + \|i g_2\|_2^2 = \|g_1\|_2^2 + \|g_2\|_2^2$, and since $A g_1, A g_2 \in \ell^2(\Z; \R)$, also $\|Ag\|_2^2 = \|Ag_1\|_2^2 + \|Ag_2\|_2^2$.
Hence $A$ is bounded below on $L^2_{\mathrm{Herm}}(J)$ (equivalently $A^*$ is surjective) if and only if $\Lambda_0$ is a sampling set for $PW_J$, which forces $D^-(\Lambda_0) \ge |J| = 2(b-a)$ by~\cite{Lan67}.

For~(2), pick $\delta \in (0, \xi_*)$ with $[\xi_* - \delta, \xi_* + \delta] \subset (a, b)$ and a nonzero real even $\psi \in C_c^\infty((-\delta, \delta))$ (so $\widehat{\psi} \in \Sc(\R)$ is real-valued).
For all $j$ large enough that $L_j \ge 1$, on the $j$-th density-$D$ plateau $[c_j - L_j/2, c_j + L_j/2]$ (where $\Lambda_0$ agrees with $\frac{1}{D}\Z + \tau_j$), define
\[
f_j(x) := \sin\bigl(\pi k D(x - \tau_j)\bigr)\,\widehat{\psi}\!\left(\frac{x - c_j}{\sqrt{L_j}}\right) \in PW_J.
\]
Because $L_j \ge 1$, the two frequency sidebands $[\pm\xi_* - \delta/\sqrt{L_j}, \pm\xi_* + \delta/\sqrt{L_j}] \subset J$ are disjoint, so Plancherel gives the exact norm $\|f_j\|_2^2 = \frac{1}{2}\sqrt{L_j}\|\widehat{\psi}\|_2^2$.
Inside the plateau, every $\lambda_n$ lies in $\frac{1}{D}\Z + \tau_j$, so $\sin(\pi k D(\lambda_n - \tau_j)) = \sin(\pi k m) = 0$ for some $m \in \Z$, whereas outside $|x - c_j| > L_j/2$ bounded density of $\Lambda_0$ and Schwartz decay of $\widehat{\psi}$ give $\sum_{\text{outside}} |f_j(\lambda_n)|^2 = O_N(L_j^{-N}) \to 0$.
Thus $\sum_n |f_j(\lambda_n)|^2 / \|f_j\|_2^2 \to 0$, so $\Lambda_0$ is not a sampling set for $PW_J$.
\end{proof}

\section{Exact exponential versus stretched-exponential decay dichotomy}\label{sec:thm3}

Figure~\ref{fig:decay-phase} summarizes the sharp dichotomy established by Theorem~\ref{thm:3} on the stretched-exponential decay scale: exponential decay ($p = 1$) forces uniform density with $O(1)$ discrepancy via strip analyticity of $\widehat{f}$, whereas every stretched-exponential rate $\exp(-c|x|^p)$ ($0 < p < 1$) admits non-uniform level-zero tilings via an infinite sinc-product construction.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, x=1.0cm, y=1.0cm, font=\small]
  \definecolor{priorGreen}{RGB}{192,226,196}
  \definecolor{newGreen}{RGB}{36,134,68}
  \definecolor{newGreenFill}{RGB}{126,204,148}
  \definecolor{failRed}{RGB}{198,52,52}
  \definecolor{failRedFill}{RGB}{244,186,186}
  \definecolor{openGray}{RGB}{238,240,242}
  \definecolor{inkGray}{RGB}{82,88,96}

  \node[font=\bfseries\normalsize] at (9.30, 7.12) {Level-Zero Tile Decay-Rate Dichotomy on the Stretched-Exponential Scale $\exp(-c|x|^p)$};

  \node[anchor=west, font=\bfseries\small, text=black!85] at (0.15, 6.46) {BEFORE (Prior Literature)};
  \draw[black!35, rounded corners=3pt, fill=white, line width=0.6pt] (0.00, 4.44) rectangle (18.60, 6.18);

  \fill[openGray] (0.35, 4.72) rectangle (15.05, 5.90);
  \draw[inkGray, dashed, line width=0.7pt] (0.35, 4.72) rectangle (15.05, 5.90);
  \node[align=center, font=\footnotesize, text=black!86] at (7.70, 5.31) {\textbf{? Open:} Decay threshold across $L^1(\R)$, $\Sc(\R)$, and stretched-exponential tiles unknown\\{\scriptsize (exponential decay $p \ge 1$: uniform density via~\cite[Thm.~2.1, Lem.~3.2]{KL21}, without $O(1)$ discrepancy)}};

  \fill[priorGreen] (15.05, 4.72) rectangle (18.25, 5.90);
  \draw[green!45!black, line width=0.9pt] (15.05, 4.72) rectangle (18.25, 5.90);
  \node[align=center, font=\scriptsize, text=green!20!black] at (16.65, 5.31) {\textbf{Compact support}\\Periodic~\cite{KL96}\\($w = 1$:~\cite{LM91})};

  \draw[-{Stealth[length=3.0mm,width=2.4mm]}, line width=1.4pt, black!70] (9.30, 4.30) -- (9.30, 3.68);
  \node[anchor=west, font=\bfseries\scriptsize, text=black!75] at (9.55, 3.99) {Theorem~\ref{thm:3}};

  \node[anchor=west, font=\bfseries\small, text=black!85] at (0.15, 3.56) {AFTER (This Paper: Theorem~\ref{thm:3})};
  \draw[black!35, rounded corners=3pt, fill=white, line width=0.6pt] (0.00, 0.88) rectangle (18.60, 3.30);

  \fill[failRedFill] (0.35, 1.76) rectangle (8.75, 3.00);
  \fill[pattern=north east lines, pattern color=failRed!32!black] (0.35, 1.76) rectangle (8.75, 3.00);
  \draw[failRed!82!black, line width=0.95pt] (0.35, 1.76) rectangle (8.75, 3.00);
  \node[align=center, font=\scriptsize, text=failRed!80!black, fill=white, fill opacity=0.96, text opacity=1, draw=failRed!75!black, line width=0.55pt, rounded corners=1.8pt, inner sep=2.6pt] at (4.55, 2.38) {\textbf{Disproved (Thm.~\ref{thm:3}(2)): Non-uniform}\\$\Sc(\R)$ and all $\exp(-c|x|^p)$ ($0 < p < 1$)};

  \fill[openGray] (8.75, 1.76) rectangle (11.35, 3.00);
  \draw[inkGray, dashed, line width=0.75pt] (8.75, 1.76) rectangle (11.35, 3.00);
  \node[align=center, font=\scriptsize, text=black!84] at (10.05, 2.38) {\textbf{Sub-exp.}\\Denjoy--Carleman\\/ Ingham};

  \fill[newGreenFill] (11.35, 1.76) rectangle (15.05, 3.00);
  \draw[newGreen!80!black, line width=1.0pt] (11.35, 1.76) rectangle (15.05, 3.00);
  \node[align=center, font=\scriptsize, text=green!14!black, fill=white, fill opacity=0.96, text opacity=1, draw=newGreen!80!black, line width=0.55pt, rounded corners=1.8pt, inner sep=2.2pt] at (13.20, 2.38) {\textbf{Thm.~\ref{thm:3}(1): Uniform}\\$O(1)$ discrepancy\\($\int |f|e^{\delta|x|}dx < \infty$)};

  \fill[priorGreen] (15.05, 1.76) rectangle (18.25, 3.00);
  \draw[green!45!black, line width=0.9pt] (15.05, 1.76) rectangle (18.25, 3.00);
  \node[align=center, font=\scriptsize, text=green!20!black] at (16.65, 2.38) {\textbf{Compact support}\\Periodic~\cite{KL96}\\($p = \infty$)};

  \draw[->, black!85, line width=0.95pt] (0.35, 1.42) -- (18.35, 1.42);
  \foreach \x/\lbl in {0.65/{$L^1(\R)$}, 2.65/{$\Sc(\R)$}, 5.75/{$0 < p < 1$}, 8.75/{$p \uparrow 1$}, 11.35/{$p = 1$ ($\delta|x|$)}, 13.75/{$p > 1$ ($|x|^2$)}, 16.65/{Compact ($p = \infty$)}} {
    \draw[black!75, line width=0.7pt] (\x, 1.32) -- (\x, 1.52);
    \node[anchor=north, font=\scriptsize] at (\x, 1.28) {\lbl};
  }

  \draw[black!30, rounded corners=3pt, fill=white, line width=0.55pt] (0.00, 0.00) rectangle (18.60, 0.62);

  \fill[failRedFill, draw=failRed!85!black, line width=0.8pt] (0.45, 0.17) rectangle (0.95, 0.45);
  \fill[pattern=north east lines, pattern color=failRed!80!black] (0.45, 0.17) rectangle (0.95, 0.45);
  \node[anchor=west, font=\scriptsize] at (1.08, 0.31) {\textbf{Disproved} (non-uniform, Thm.~\ref{thm:3}(2))};

  \fill[openGray, draw=inkGray, dashed, line width=0.7pt] (6.80, 0.17) rectangle (7.30, 0.45);
  \node[anchor=west, font=\scriptsize] at (7.43, 0.31) {Sub-exp.\ transition};

  \fill[newGreenFill, draw=newGreen!80!black, line width=0.8pt] (10.45, 0.17) rectangle (10.95, 0.45);
  \node[anchor=west, font=\scriptsize] at (11.08, 0.31) {\textbf{Uniform, $O(1)$} (Thm.~\ref{thm:3}(1))};

  \fill[priorGreen, draw=green!45!black, line width=0.6pt] (15.30, 0.17) rectangle (15.80, 0.45);
  \node[anchor=west, font=\scriptsize] at (15.93, 0.31) {Prior~\cite{KL96}};
\end{tikzpicture}%
}
\caption{Tile decay-rate phase diagram along the stretched-exponential scale $\exp(-c|x|^p)$ (\emph{BEFORE} on top, \emph{AFTER} below, faster decay left to right). On this one-parameter scale, Theorem~\ref{thm:3} pinpoints exponential decay ($p = 1$) as the exact threshold: every tile with an integrable exponential moment $\int_{\R}|f(x)|e^{\delta|x|}\,dx < \infty$ ($p \ge 1$) forces uniform density with $O(1)$ discrepancy (Theorem~\ref{thm:3}(1)), whereas $\Sc(\R)$ and every stretched-exponential rate $\exp(-c|x|^p)$ ($0 < p < 1$) admit non-uniform level-zero tilings (Theorem~\ref{thm:3}(2)). Between $p < 1$ and $p = 1$, finer logarithmic rates separate along the classical Denjoy--Carleman quasianalyticity versus Ingham non-quasianalyticity integral $\int_1^\infty \varphi(t)t^{-2}\,dt$.}
\label{fig:decay-phase}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:3}(1)]
Since $\int_{\R} |f(x)| e^{\delta|x|}\,dx < \infty$, the Fourier transform $\widehat{f}(\xi)$ extends holomorphically to the strip $\{|\operatorname{Im}\xi| < \delta/(2\pi)\}$ and is not identically zero; hence its real zero set $Z(\widehat{f}) := \{\xi \in \R : \widehat{f}(\xi) = 0\}$ is closed and discrete in $\R$ (with no accumulation point in $\R$).

We next show $\supp(\widehat{\delta_\Lambda}) \subseteq Z(\widehat{f})$ directly without invoking Wiener's Tauberian theorem (note that $\supp(\widehat{\delta_\Lambda}) \setminus \{0\} \subseteq Z(\widehat{f})$ is already a special case of~\cite[Theorem~2.1]{KL21}).
For any $\psi \in C_c^\infty(\R)$, put $\varphi := \widehat{f} \cdot \psi \in C_c^\infty(\R)$.
By Fubini's theorem, $\widehat{\varphi}(\lambda) = \int_{\R} f(x)\widehat{\psi}(x + \lambda)\,dx = \int_{\R} f(u - \lambda)\widehat{\psi}(u)\,du$.
Since $\widehat{\psi} \in \Sc(\R)$ and $M(\Lambda) = M < \infty$, by~\eqref{eq:centered-tail} we have $\sup_x \sum_{\lambda \in \Lambda} |\widehat{\psi}(x + \lambda)| \le C(\psi, M) < \infty$; substituting $x = u - \lambda$ and applying Tonelli's theorem gives $\sum_{\lambda \in \Lambda} \int_{\R} |f(u - \lambda)|\,|\widehat{\psi}(u)|\,du = \int_{\R} |f(x)| \sum_{\lambda \in \Lambda} |\widehat{\psi}(x + \lambda)|\,dx \le C(\psi, M)\|f\|_1 < \infty$.
Fubini--Tonelli therefore yields
\[
\langle \widehat{\delta_\Lambda}, \widehat{f} \cdot \psi \rangle
= \sum_{\lambda \in \Lambda} \widehat{\varphi}(\lambda)
= \int_{\R} \left(\sum_{\lambda \in \Lambda} f(u - \lambda)\right) \widehat{\psi}(u)\,du
= 0.
\]
For any $\chi \in C_c^\infty(\R \setminus Z(\widehat{f}))$, setting $\psi := \chi/\widehat{f} \in C_c^\infty(\R)$ gives $\langle \widehat{\delta_\Lambda}, \chi \rangle = 0$, proving $\supp(\widehat{\delta_\Lambda}) \subseteq Z(\widehat{f})$.

By discreteness of $Z(\widehat{f})$, choose $\eta > 0$ so that $(-\eta, \eta) \cap Z(\widehat{f}) \subseteq \{0\}$.
Then $\supp(\widehat{\delta_\Lambda}) \cap (-\eta, \eta) \subseteq \{0\}$, and Lemma~\ref{lem:isolated-origin} immediately gives $\widehat{\delta_\Lambda}|_{(-\eta, \eta)} = c_0 \delta_0$ ($c_0 > 0$), uniform density $D(\Lambda) = c_0$ with uniformly bounded $O(1)$ discrepancy, and the nonzero-level Schwartz tiling $\theta + \Lambda = c_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3}(2)]
Fix $p \in (0, 1)$, $0 < D^- < D^+ < \infty$, and $[a, b] \subset (0, D^-/2)$, and take $\Lambda$ from Theorem~\ref{thm:1} with $\widehat{\delta_\Lambda}|_{(-b,-a)\cup(a,b)} = 0$.
Put $s := 1/p > 1$, set $r_j := A j^{-s}$ ($j \ge 1$) with $A = A(p, b - a) > 0$ small enough that $R := \sum_{j=1}^\infty r_j < \frac{b-a}{4}$, and define the infinite sinc product (with the convention $\frac{\sin 0}{0} := 1$)
\[
h(x) := \prod_{j=1}^\infty \frac{\sin(2\pi r_j x)}{2\pi r_j x},
\qquad
f(x) := 2\cos\bigl(\pi(a + b)x\bigr)\, h(x).
\]
Each factor has modulus at most~$1$, and for any $x \in \R$, setting $N := \lfloor (\pi A |x|)^p \rfloor$ gives $2\pi r_j |x| \ge 2$ for every $1 \le j \le N$, hence $|\frac{\sin(2\pi r_j x)}{2\pi r_j x}| \le \frac{1}{2}$ for $1 \le j \le N$ and
\[
|h(x)| \le 2^{-N} \le 2\exp\bigl(-(\log 2)(\pi A)^p |x|^p\bigr),
\qquad
|f(x)| \le 4\exp\bigl(-c |x|^p\bigr) \quad \bigl(c := (\log 2)(\pi A)^p > 0\bigr).
\]
In particular, since $\sum_{j=1}^\infty r_j^2 < \infty$ (as $s = 1/p > 1$) and $1 - \frac{\sin t}{t} = O(t^2)$, the partial products $h_m(x) := \prod_{j=1}^m \frac{\sin(2\pi r_j x)}{2\pi r_j x}$ converge uniformly on compact subsets of $\R$ to $h$, so $h$ is continuous on $\R$ and $h \in L^1(\R)$ decays faster than every polynomial.
For every $m \ge 2$, the convolution $\mu_m := u_1 * \dots * u_m$ of compactly supported $L^2$ probability densities $u_j := \frac{1}{2r_j}\one_{[-r_j, r_j]}$ is continuous with $\supp(\mu_m) \subseteq [-R, R]$ and satisfies $\widehat{\mu_m} = h_m$, where $h_m \in L^1(\R)$ converges pointwise to $h$ and is uniformly dominated by $|h_m(x)| \le \min(1, (2\pi r_1 |x|)^{-1})\min(1, (2\pi r_2 |x|)^{-1}) \in L^1(\R)$.
By pointwise Fourier inversion and Dominated Convergence, $\mu_m(\xi) = \int_{\R} h_m(x) e^{2\pi i x \xi}\,dx$ converges uniformly on $\R$ to $g_0(\xi) := \int_{\R} h(x) e^{2\pi i x \xi}\,dx$, so $g_0(\xi) = 0$ for every $|\xi| > R$.
Because $x^k h(x) \in L^1(\R)$ for all $k \ge 0$ and $h$ is even and continuous, $\widehat{h} = g_0 \in C_c^\infty(\R)$ with $\supp(g_0) \subseteq [-R, R]$, so Fourier inversion $h(x) = \int_{\R} g_0(\xi) e^{2\pi i x \xi}\,d\xi$ holds pointwise everywhere and $h \in \Sc(\R)$ (since $g_0 \in C_c^\infty(\R) \subset \Sc(\R)$).
Thus $f \in \Sc(\R)$ is real, even, nonzero ($f(0) = 2$), and satisfies $\supp(\widehat{f}) \subseteq \pm[\frac{a+b}{2} - R, \frac{a+b}{2} + R] \subset (-b, -a) \cup (a, b)$, whence $\sum_{\lambda \in \Lambda} f(x - \lambda) = 0$ everywhere with the convergence properties of~\eqref{eq:centered-tail}.
\end{proof}

\section{Higher-dimensional product and zero-parallelogram irreducible tilings}\label{sec:thm4}

We first verify Theorem~\ref{thm:4}(1) for the product set $\Lambda_{\mathrm{prod}} = \Lambda_1 \times \Z^{d-1}$ as an unperturbed base, and then break every affine product structure and translation symmetry via a Sidon seed in coordinate~$2$ compensated by a coordinate-$1$ Banach contraction (Figure~\ref{fig:thm4-2d}).

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, x=1.16cm, y=1.06cm, font=\small]
  \definecolor{priorRedInk}{RGB}{176,92,92}
  \definecolor{failRed}{RGB}{198,52,52}
  \definecolor{shiftBlue}{RGB}{18,76,156}
  \definecolor{inkSlate}{RGB}{55,65,80}

  \begin{scope}[shift={(0.0, 0.0)}]
    \node[anchor=west, font=\bfseries\footnotesize] at (0.0, 5.45) {(a) Reducible product $\Lambda_{\mathrm{prod}} = \Lambda_1 \times \Z$ (Thm.~\ref{thm:4}(1))};

    \draw[black!35, rounded corners=3pt, fill=black!2] (0.0, 0.0) rectangle (6.95, 5.15);
    \draw[->, black!70, line width=0.7pt] (0.48, 0.85) -- (6.52, 0.85) node[right, font=\scriptsize] {$x_1$};
    \draw[->, black!70, line width=0.7pt] (0.68, 0.65) -- (0.68, 4.66) node[right, font=\scriptsize] {$x_2$};

    \node[font=\tiny\itshape, text=black!65] at (1.72, 4.86) {dense ($D^+$)};
    \node[font=\tiny\itshape, text=black!65] at (5.42, 4.86) {sparse ($D^-$)};

    \foreach \y/\lbl in {1.45/$1$, 2.55/$2$, 3.65/$3$} {
      \draw[black!22, dashed, line width=0.5pt] (0.68, \y) -- (6.35, \y);
      \node[anchor=east, font=\scriptsize] at (0.60, \y) {\lbl};
    }

    \fill[black!10] (2.24, 1.45) rectangle (3.16, 2.55);
    \draw[inkSlate, line width=1.1pt, dashed] (2.24, 1.45) -- (3.16, 1.45) -- (3.16, 2.55) -- (2.24, 2.55) -- cycle;
    \node[font=\tiny\bfseries, text=inkSlate, fill=white, inner sep=1pt] at (2.70, 2.00) {parallelogram};

    \draw[->, inkSlate, line width=1.2pt] (5.44, 1.56) -- (5.44, 2.44);
    \node[right, font=\scriptsize\bfseries, text=inkSlate] at (5.50, 2.00) {$+e_2$ sym.};

    \foreach \y in {1.45, 2.55, 3.65} {
      \foreach \x in {1.02, 1.56, 2.24, 3.16, 4.22, 5.44} {
        \fill[priorRedInk] (\x, \y) circle (2.1pt);
      }
    }

    \node[font=\scriptsize, text=black!82] at (3.48, 0.30) {Affine product; $\infty$ points on each $\{x_2 = n_2\}$};
  \end{scope}

  \draw[-{Stealth[length=3mm,width=2.3mm]}, line width=1.3pt, black!65] (7.18, 2.60) -- (7.94, 2.60);

  \begin{scope}[shift={(8.18, 0.0)}]
    \node[anchor=west, font=\bfseries\footnotesize] at (0.0, 5.45) {(b) Zero-parallelogram $\Lambda$ (Thm.~\ref{thm:4}(2); scaled)};

    \draw[failRed!80!black, rounded corners=3pt, fill=white, line width=0.95pt] (0.0, 0.0) rectangle (6.95, 5.15);
    \draw[->, black!70, line width=0.7pt] (0.48, 0.85) -- (6.52, 0.85) node[right, font=\scriptsize] {$x_1$};
    \draw[->, black!70, line width=0.7pt] (0.68, 0.65) -- (0.68, 4.66) node[right, font=\scriptsize] {$x_2$};

    \node[font=\tiny\itshape, text=failRed!70!black] at (1.72, 4.86) {dense ($D^+$)};

    \foreach \y/\lbl in {1.45/$1$, 2.55/$2$, 3.65/$3$} {
      \draw[black!15, dotted, line width=0.5pt] (0.68, \y) -- (6.35, \y);
      \node[anchor=east, font=\scriptsize] at (0.60, \y) {\lbl};
    }

    \fill[black!8] (2.02, 1.7148) -- (3.40, 1.6432) -- (2.92, 2.7266) -- (2.47, 2.9269) -- cycle;
    \draw[inkSlate, line width=1.0pt, dotted] (2.02, 1.7148) -- (3.40, 1.6432) -- (2.92, 2.7266) -- (2.47, 2.9269) -- cycle;
    \node[font=\tiny\bfseries, text=inkSlate, fill=white, inner sep=1pt] at (2.70, 2.30) {no parallelogram};

    \foreach \bx/\by/\dx/\dy in {
      1.02/1.45/0.14/0.3708, 1.56/1.45/0.16/0.3373, 2.24/1.45/-0.22/0.2648, 3.16/1.45/0.24/0.1932, 4.22/1.45/-0.24/0.1506, 5.44/1.45/0.24/0.1638,
      1.02/2.55/-0.14/0.1461, 1.56/2.55/-0.15/0.1981, 2.24/2.55/0.23/0.3769, 3.16/2.55/-0.24/0.1766, 4.22/2.55/0.24/0.3363, 5.44/2.55/-0.24/0.3561,
      1.02/3.65/0.14/0.2752, 1.56/3.65/0.16/0.1812, 2.24/3.65/-0.22/0.3268, 3.16/3.65/0.23/0.3388, 4.22/3.65/-0.24/0.2671, 5.44/3.65/0.24/0.3323
    } {
      \draw[black!45, fill=white] (\bx, \by) circle (1.35pt);
      \draw[shiftBlue, densely dashed, line width=0.85pt] (\bx, \by) -- (\bx, \by+\dy);
      \draw[black!85, line width=0.95pt] (\bx, \by+\dy) -- (\bx+\dx, \by+\dy);
      \fill[failRed!85!black] (\bx+\dx, \by+\dy) circle (1.95pt);
    }

    \draw[black!35, fill=white, rounded corners=2pt, line width=0.5pt] (3.04, 4.24) rectangle (6.86, 5.06);
    \draw[shiftBlue, densely dashed, line width=1.0pt] (3.20, 4.90) -- (3.72, 4.90);
    \node[anchor=west, font=\tiny, inner sep=0pt] at (3.82, 4.90) {Sidon seed $\beta_n^{(2)} e_2$ (Step~2)};
    \draw[black!85, line width=1.0pt] (3.20, 4.66) -- (3.72, 4.66);
    \node[anchor=west, font=\tiny, inner sep=0pt] at (3.82, 4.66) {Banach shift $\alpha_n e_1$ (Step~3)};
    \draw[black!45, fill=white] (3.28, 4.42) circle (1.35pt);
    \draw[->, black!65, line width=0.6pt] (3.36, 4.42) -- (3.60, 4.42);
    \fill[failRed!85!black] (3.68, 4.42) circle (1.75pt);
    \node[anchor=west, font=\tiny, inner sep=0pt] at (3.82, 4.42) {base $\mu_n \to$ final $\Lambda$};

    \node[font=\scriptsize, text=black!82] at (3.48, 0.30) {All $x_2$-coordinates Sidon-distinct; $\#(\Lambda \cap \{x_2 = c\}) \le 1$};
  \end{scope}
\end{tikzpicture}%
}
\caption{Construction of zero-parallelogram irreducible tilings in $\R^d$ ($d = 2$ shown; horizontal gap widens left-to-right from $D^+$ to $D^-$). (a)~The reducible base product $\Lambda_{\mathrm{prod}} = \Lambda_1 \times \Z$ (muted-red points) retains parallelograms (dashed slate rectangle on adjacent columns) and vertical translation symmetry $+e_2$. (b)~Starting from hollow base points $\mu_n$, applying an inductive positive Sidon seed $\beta_n^{(2)} e_2$ (dashed blue vertical segments) followed by a compensating horizontal Banach shift $\alpha_n e_1$ (solid black horizontal segments, exaggerated for legibility) produces the bold-red final set $\Lambda$, preserving $\widehat{\delta_\Lambda}|_{Q_{\mathrm{axis}}^*} = 0$ and all cube/ball density spectra while breaking every parallelogram (dotted slate quadrilateral) and every nonzero translation symmetry.}
\label{fig:thm4-2d}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:4}(1)]
Uniform discreteness, relative density, the tensor identity $\widehat{\delta_{\Lambda_{\mathrm{prod}}}} = \widehat{\delta_{\Lambda_1}} \otimes \delta_{\Z^{d-1}} = 0$ on $((-b_1, -a_1) \cup (a_1, b_1)) \times \R^{d-1}$ (using Poisson summation $\widehat{\delta_{\Z^{d-1}}} = \delta_{\Z^{d-1}}$), and the cube density spectra $\ABeur^{\mathrm{cube}}(\Lambda_{\mathrm{prod}}) = [D^-, D^+]$, $\Asym^{\mathrm{cube}}(\Lambda_{\mathrm{prod}}) = [d_-, d_+]$ follow immediately from Theorem~\ref{thm:1} (and non-existence of nonzero-level tilings when $D^- < D^+$ follows from~\cite[Theorem~1.1 and Section~1.1]{KL21}, as the Fubini argument of Corollary~\ref{cor:1.2} carries over verbatim to cubes in $\R^d$).
The sliding and centered Euclidean-ball density spectra $\ABeur^{\mathrm{ball}}(\Lambda_{\mathrm{prod}}) = [D^-, D^+]$ and $\Asym^{\mathrm{ball}}(\Lambda_{\mathrm{prod}}) = [d_-, d_+]$ follow from Appendix~\ref{app:ball-slabs}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:4}(2)]
We proceed in four steps (note that the zero-parallelogram condition~(c) is the classical Sidon, or $B_2$, property).

\emph{Step 1 (Base gaps and tensor-product Wirtinger--Bernstein frame).}
Fix $\delta_1 := \frac{1}{2}\min\bigl(\frac{1}{4D^+},\; \frac{1}{4}(\frac{1}{2b_1} - \frac{1}{D^-})\bigr) > 0$.
Replacing $\frac{1}{8D^+ C_R}$ by $\frac{\delta_1}{C_R}$ in Lemma~\ref{lem:contraction} (and taking $C_0$ correspondingly larger) yields $\Lambda_1 = \{\lambda_{n_1}^{(1)}\}$ from Theorem~\ref{thm:1} with 1D perturbation $\|\alpha^{(1)}\|_\infty \le \delta_1$, so consecutive gaps of $\Lambda_1$ lie in $[g_{\min}, g_{\max}] := [\frac{1}{D^+} - 2\delta_1,\; \frac{1}{D^-} + 2\delta_1]$ with $g_{\min} \ge \frac{1}{2D^+}$ and $2b_1 g_{\max} < 1$.
Put $\mu_n := (\lambda_{n_1}^{(1)}, n_2, \dots, n_d)$ for $n = (n_1, \dots, n_d) \in \Z^d$, $\Omega := [-b_1, b_1] \times [-1/4, 1/4]^{d-1}$, $H_\Omega := L^2_{\mathrm{Herm}}(\Omega)$, and $H_Q := L^2_{\mathrm{Herm}}(Q_{\mathrm{axis}}^*)$, and define the sampling operator $A_d : H_Q \to \ell^2(\Z^d; \R)$ by $(A_d G)_n := \int_{Q_{\mathrm{axis}}^*} G(\xi) e^{2\pi i \mu_n \cdot \xi}\,d\xi$.

Take first $G \in C_c^\infty(\Omega^\circ) \cap H_\Omega$ (dense in $H_\Omega$) and $h(x) := \int_\Omega G(\xi) e^{2\pi i x \cdot \xi}\,d\xi \in \Sc(\R^d; \R)$.
For each fixed $\tilde{x} = (x_1, \dots, x_{d-1}) \in \R^{d-1}$, apply Lemma~\ref{lem:frame}(2) in coordinate $x_d$ (gaps~$1$, band $[-1/4, 1/4]$, constants $1/4$ and $9/4$) and integrate over $\tilde{x} \in \R^{d-1}$ by Tonelli's theorem to obtain $\frac{1}{4}\|h\|_{L^2(\R^d)}^2 \le \sum_{n_d \in \Z} \int_{\R^{d-1}} |h(\tilde{x}, n_d)|^2\,d\tilde{x} \le \frac{9}{4}\|h\|_{L^2(\R^d)}^2$.
By Fubini's theorem, for every fixed $n_d \in \Z$ the real-valued slice $\tilde{x} \mapsto h(\tilde{x}, n_d)$ has $(d-1)$-dimensional Fourier transform in $H_{\Omega'}$ ($\Omega' := [-b_1, b_1] \times [-1/4, 1/4]^{d-2}$).
Inducting down to coordinate~$1$ (where Lemma~\ref{lem:frame}(2), applied with effective density bounds $g_{\max}^{-1}$ and $g_{\min}^{-1}$, gives constants $c_{\mathrm{1D}} := (1 - 2b_1 g_{\max})^2 / g_{\max} > 0$ and $C_{\mathrm{1D}} := (1 + 2b_1 g_{\max})^2 / g_{\min}$), applying Plancherel's theorem, and extending by continuity to all $G \in H_\Omega$ (and restricting to $H_Q \subseteq H_\Omega$) yield
\[
c_{\mathrm{tot}} \|G\|_{H_\Omega}^2 \;\le\; \sum_{n \in \Z^d} |h(\mu_n)|^2 \;\le\; C_{\mathrm{tot}} \|G\|_{H_\Omega}^2,
\qquad c_{\mathrm{tot}} := c_{\mathrm{1D}} 4^{-(d-1)}, \quad C_{\mathrm{tot}} := C_{\mathrm{1D}} (9/4)^{d-1}.
\]
In particular, $\|A_d^*\| = \|A_d\| \le \sqrt{C_{\mathrm{tot}}}$, and by the Neumann-series argument of Lemma~\ref{lem:frame}(3), the operator $L_d(\alpha)(\xi) := (-2\pi i \xi_1 (A_d^*\alpha)(\xi))|_{Q_{\mathrm{axis}}^*}$ admits a bounded right inverse $R_d : H_Q \to \ell^2(\Z^d; \R)$ with $\|R_d\| \le \frac{1}{2\pi a_1 \sqrt{c_{\mathrm{tot}}}}$.

\emph{Step 2 (Inductive Sidon seed in coordinate~$2$).}
Enumerate $\Z^d = \{n^{(1)}, n^{(2)}, \dots\}$.
Given $\varepsilon_0 > 0$ (fixed in Step~3), inductively choose $\beta_{n^{(k)}}^{(2)} \in (0, \varepsilon_0 2^{-k})$ so that $y_k := n_2^{(k)} + \beta_{n^{(k)}}^{(2)}$ avoids the finite set
\[
\mathcal{E}_k := \{y_i : i < k\} \cup \{y_i + y_j - y_\ell : i, j, \ell < k\} \cup \{(y_i + y_j)/2 : i, j < k\}.
\]
Then $\|\beta^{(2)}\|_2 \le \varepsilon_0/\sqrt{3} < \varepsilon_0$, all $y_k$ are pairwise distinct, and $y_a + y_d = y_b + y_c$ forces $\{a, d\} = \{b, c\}$ (otherwise, after cancelling any common index via pairwise distinctness so $\{a, d\} \cap \{b, c\} = \emptyset$, the maximum index $k := \max(a, b, c, d)$ occurs on only one side and satisfies $y_k \in \mathcal{E}_k$).

\emph{Step 3 (Coordinate-$1$ Banach contraction).}
Put $\lambda_n := \mu_n + \alpha_n e_1 + \beta_n^{(2)} e_2$ and $\Lambda := \{\lambda_n : n \in \Z^d\}$, and decompose
\begin{align*}
e^{-2\pi i(\xi_1\alpha_n + \xi_2\beta_n^{(2)})} - 1
&= -2\pi i \xi_1 \alpha_n + \bigl(e^{-2\pi i \xi_2 \beta_n^{(2)}} - 1\bigr) \\
&\quad + q(2\pi \xi_1 \alpha_n) + \bigl(e^{-2\pi i \xi_1 \alpha_n} - 1\bigr)\bigl(e^{-2\pi i \xi_2 \beta_n^{(2)}} - 1\bigr).
\end{align*}
Define
\begin{align*}
G_\beta(\xi) &:= \sum_{n \in \Z^d} \bigl(e^{-2\pi i \xi_2 \beta_n^{(2)}} - 1\bigr) e^{-2\pi i \xi \cdot \mu_n} \in H_Q, \\
Q_d(\alpha; \beta)(\xi) &:= \sum_{n \in \Z^d} \Bigl[q(2\pi\xi_1\alpha_n) + \bigl(e^{-2\pi i \xi_1 \alpha_n} - 1\bigr)\bigl(e^{-2\pi i \xi_2 \beta_n^{(2)}} - 1\bigr)\Bigr] e^{-2\pi i \xi \cdot \mu_n} \in H_Q.
\end{align*}
Writing $e^{-2\pi i \xi_2 \beta_n^{(2)}} - 1 = -2\pi i \xi_2 \beta_n^{(2)} + q(2\pi \xi_2 \beta_n^{(2)})$, applying the Bessel bound $\|A_d^*\| \le \sqrt{C_{\mathrm{tot}}}$ to the linear term $-2\pi i \xi_2 (A_d^* \beta^{(2)})(\xi)$, and bounding the remaining quadratic terms via $|q(t)| \le t^2/2$ and Cauchy--Schwarz ($|\xi_1| \le b_1$, $|\xi_2| \le 1/4$) give
\begin{align*}
\|G_\beta\|_{H_Q} &\le \frac{\pi}{2}\sqrt{C_{\mathrm{tot}}}\,\varepsilon_0 + \sqrt{|Q_{\mathrm{axis}}^*|}\,\frac{\pi^2}{8}\varepsilon_0^2, \\
\|Q_d(\alpha; \beta) - Q_d(\tilde{\alpha}; \beta)\|_{H_Q} &\le \sqrt{|Q_{\mathrm{axis}}^*|}\bigl[(2\pi b_1)^2(\|\alpha\|_2 + \|\tilde{\alpha}\|_2) + \pi^2 b_1 \|\beta^{(2)}\|_2\bigr]\|\alpha - \tilde{\alpha}\|_2.
\end{align*}
Choose $r_d > 0$ small enough that $r_d \|R_d\| < \frac{1}{8}\min(g_{\min}, 1)$ and $2\sqrt{|Q_{\mathrm{axis}}^*|}(2\pi b_1)^2 r_d \|R_d\|^2 < \frac{1}{4}$, and then choose $\varepsilon_0 > 0$ small enough that $\varepsilon_0 < \frac{1}{8}\min(g_{\min}, 1)$, $\sqrt{|Q_{\mathrm{axis}}^*|}\pi^2 b_1 \|R_d\| \varepsilon_0 < \frac{1}{4}$, and $\|G_\beta\|_{H_Q} \le r_d/2$.
Then $\mathcal{T}_d(y) := -G_\beta - Q_d(R_d(y); \beta)$ is a $\frac{1}{2}$-contraction on $\overline{B}_{H_Q}(0, r_d)$.
Its fixed point $y_*$ gives $\alpha := R_d(y_*) \in \ell^2(\Z^d; \R)$ with $\|\alpha\|_\infty + \|\beta^{(2)}\|_\infty < \frac{1}{4}\min(g_{\min}, 1)$ and $L_d(\alpha) + G_\beta + Q_d(\alpha; \beta) = 0$.

\emph{Step 4 (Verification).}
Fix $\varphi \in C_c^\infty(Q_{\mathrm{axis}}^*)$.
Since $\widehat{\varphi} \in \Sc(\R^d)$, the Mean Value Theorem gives $|\widehat{\varphi}(\mu_n + \alpha_n e_1 + \beta_n^{(2)} e_2) - \widehat{\varphi}(\mu_n)| = O((1 + |n|)^{-(d+1)})$, so the series $\sum_{n \in \Z^d} (\widehat{\varphi}(\mu_n + \alpha_n e_1 + \beta_n^{(2)} e_2) - \widehat{\varphi}(\mu_n))$ converges absolutely.
Truncating to $|n|_\infty \le N$ and letting $N \to \infty$ (using continuity of $L_d$, $G_\beta$, and $Q_d$ in $(\alpha^{(N)}, \beta^{(2,N)}) \to (\alpha, \beta^{(2)})$ in $\ell^2(\Z^d; \R)$) yields $\langle \widehat{\delta_\Lambda} - \widehat{\delta_{\Lambda_{\mathrm{prod}}}}, \varphi \rangle = \int_{Q_{\mathrm{axis}}^*} \varphi (L_d(\alpha) + G_\beta + Q_d(\alpha; \beta)) = 0$, whence $\widehat{\delta_\Lambda}|_{Q_{\mathrm{axis}}^*} = 0$.
Every displacement $\alpha_n e_1 + \beta_n^{(2)} e_2$ has both $\ell^\infty$ and Euclidean $\ell^2$ norm at most $|\alpha_n| + |\beta_n^{(2)}| < \delta_{\mathrm{pert}} := \frac{1}{4}\min(g_{\min}, 1)$, while distinct base points $\mu_n, \mu_m$ have $\|\mu_n - \mu_m\|_\infty \ge \min(g_{\min}, 1)$, so distinct perturbed points $\lambda_n, \lambda_m$ stay separated by $> \frac{1}{2}\min(g_{\min}, 1) > 0$ (in particular, $n \mapsto \lambda_n$ is injective with no collisions).
Hence $\Lambda$ is uniformly discrete, relatively dense, and satisfies
\[
\#\bigl(\Lambda_{\mathrm{prod}} \cap B_K(x, R - \delta_{\mathrm{pert}})\bigr)
\le \#\bigl(\Lambda \cap B_K(x, R)\bigr)
\le \#\bigl(\Lambda_{\mathrm{prod}} \cap B_K(x, R + \delta_{\mathrm{pert}})\bigr)
\]
for both $K = \mathrm{cube}$ and $K = \mathrm{ball}$.
Because $\Lambda_{\mathrm{prod}}$ has bounded density, the boundary shell $B_K(x, R + \delta_{\mathrm{pert}}) \setminus B_K(x, R - \delta_{\mathrm{pert}})$ contains $O_d(R^{d-1})$ points uniformly in $x \in \R^d$; dividing by $\Vol_d(B_K(x, R))$ gives $\bigl|\#(\Lambda \cap B_K(x, R)) - \#(\Lambda_{\mathrm{prod}} \cap B_K(x, R))\bigr| / \Vol_d(B_K(x, R)) = O_d(R^{-1}) \to 0$ uniformly in $x$, preserving $\ABeur^K$ and $\Asym^K$ identically.

Finally, coordinate~$2$ is untouched by $\alpha_n e_1$, so projecting any relation $\lambda_{n^{(a)}} + \lambda_{n^{(d)}} = \lambda_{n^{(b)}} + \lambda_{n^{(c)}}$ onto coordinate~$2$ yields $y_a + y_d = y_b + y_c$, forcing $\{a, d\} = \{b, c\}$.
Any invertible affine image $A(\Gamma_1 \times \Gamma_2) + v$ ($A \in \mathrm{GL}_d(\R)$, $u_1 \neq u_2 \in \Gamma_1$, $w_1 \neq w_2 \in \Gamma_2$) contains the non-degenerate parallelogram $(A(u_1, w_1) + v) + (A(u_2, w_2) + v) = (A(u_1, w_2) + v) + (A(u_2, w_1) + v)$, which is impossible.
Likewise, if $\Lambda + v = \Lambda$ for some $v \neq 0$, pick $\lambda_1 \in \Lambda$ and then choose $\lambda_2 \in \Lambda \setminus \{\lambda_1, \lambda_1 \pm v\}$ (possible since $\Lambda$ is infinite); then $\lambda_1 + (\lambda_2 + v) = (\lambda_1 + v) + \lambda_2$ is a non-degenerate parallelogram ($\{\lambda_1, \lambda_2 + v\} \neq \{\lambda_1 + v, \lambda_2\}$), also impossible.
Pairwise distinctness of $\{y_k\}$ gives $\#(\Lambda \cap \{x_2 = c\}) \le 1$ for every $c \in \R$.
\end{proof}

\section{Discussion}\label{sec:discussion}

The results above complete the basic density picture for bounded-density level-zero tilings of $\R$.
At nonzero levels, uniform density is automatic~\cite{KL96,KL21}; at level zero, uniform density fails completely in the Schwartz class (Theorem~\ref{thm:1}) and even for every stretched-exponential decay rate $\exp(-c|x|^p)$ with $p \in (0, 1)$ (Theorem~\ref{thm:3}(2)), yet is restored with uniformly bounded $O(1)$ discrepancy as soon as $f$ has exponential decay (Theorem~\ref{thm:3}(1)), pinpointing $p = 1$ as the exact threshold on the stretched-exponential scale.
Meanwhile, a spectral gap $(a, b)$ still enforces the sharp universal lower bound $D^-(\Lambda) \ge b - a$, with exact deterministic lattice rigidity at the zero-adjacent endpoint $a = 0$ (Theorem~\ref{thm:2}).
In every higher dimension $d \ge 2$, Theorem~\ref{thm:4} further shows that failure of uniform density is not a one-dimensional or product artifact: uniformly discrete, relatively dense level-zero Schwartz tilings realize arbitrary cube and Euclidean-ball density spectra while avoiding all non-degenerate parallelograms and nonzero translation symmetries.

Two natural open questions emerge directly from the remaining gaps between our theorems:
\begin{enumerate}
\item \emph{Spectral-gap width for non-uniform-density sets.}
Theorem~\ref{thm:2}(1) gives the universal ceiling $b - a \le D^-(\Lambda)$, whereas Theorem~\ref{thm:1} achieves every gap width $b - a < D^-(\Lambda)/2$ (which Proposition~\ref{prop:obstructions}(1) shows is the sharp barrier for real $\ell^2$-perturbation linearizations).
Note also that Lemma~\ref{lem:isolated-origin} rules out $a = 0$ whenever $D^-(\Lambda) < D^+(\Lambda)$.
Does there exist a bounded-density set $\Lambda \subset \R$ with $0 < D^-(\Lambda) < D^+(\Lambda) < \infty$ and $\widehat{\delta_\Lambda} = 0$ on a shifted open interval $(a, b)$ ($0 < a < b$) of length $b - a \ge D^-(\Lambda)/2$ (up to and including $D^-(\Lambda)$)?
\item \emph{Shifted-gap periodicity rigidity.}
When $a = 0$ and $D^-(\Lambda) = b$, Theorem~\ref{thm:2}(2) forces $\Lambda$ to be a single translated lattice.
For $a > 0$, Remark~\ref{rem:shifted-nonlattice} shows that single-lattice rigidity fails via the periodic family $\Lambda_m = \Z \cup (\Z + \frac{1}{2m})$ ($m \ge 2$) on $(m - 1, m + 1)$.
Motivated by Theorem~\ref{thm:2}(2) and this periodic family, we ask whether every bounded-density set $\Lambda \subset \R$ with $\widehat{\delta_\Lambda}|_{(a, b)} = 0$ ($a > 0$) attaining $b - a = D^-(\Lambda)$ must still have a periodic structure (a finite union of translates of a single lattice).
\end{enumerate}

\appendix

\needspace{6\baselineskip}
\section{Diffeomorphism Construction, Block Extraction, and Ball-Volume Estimates}\label{app:technical}

\subsection{\texorpdfstring{Proof of Lemma~\ref{lem:diffeo}}{Proof of Lemma 2.1}}\label{app:diffeo}
Note that $\eta_0 \in C^\infty(\R)$ satisfies $0 \le \eta_0 \le 1$, $\eta_0|_{(-\infty, 0]} \equiv 0$, $\eta_0|_{[1, \infty)} \equiv 1$, and $\eta_0^{(r)}(u) = 0$ for all $r \ge 1$ and $u \notin (0, 1)$.
We construct an even smooth slope function $\psi = \phi' \in C^\infty(\R; [u_{\min}, u_{\max}])$ on $[0, \infty)$ across cycles $k \ge 1$, extend evenly by $\psi(-t) := \psi(t)$, and set $\phi(t) := \int_0^t \psi(\tau)\,d\tau$.

For each $k \ge 1$, define independently of the recursion below
\[
W_{3k-2} := C_0 2^{3k-2}, \quad W_{3k-1} := C_0 2^{3k-1}, \quad W_{3k} := C_0 2^{3k}, \qquad P_k := k\, C_0 2^{3k},
\]
and $E_k := W_{3k-2} + P_k + W_{3k-1} + P_k + W_{3k}$.
Set $T_0 := C_0$, $v_0 := v_-$, and $\psi \equiv v_-$ on $[0, T_0]$ (matching smoothly across $t = 0$ by evenness).
For each cycle $k \ge 1$, set $v_k := v_-$ if $k$ is odd and $v_k := v_+$ if $k$ is even, and define recursively
\[
T_k' := T_{k-1} + E_k, \qquad L_k := (k+1)^2 (T_{k-1} + E_k + E_{k+1}), \qquad T_k := T_k' + L_k.
\]
Partition $[T_{k-1}, T_k]$ into six consecutive subintervals:
\begin{enumerate}
\item Ramp $3k-2$ (width $W_{3k-2}$, from $T_{k-1}$ to $t_{k,0}$): $\psi(t) = v_{k-1} + (u_{\min} - v_{k-1})\,\eta_0\bigl(\frac{t - T_{k-1}}{W_{3k-2}}\bigr)$;
\item Extreme-min plateau $I_k^-$ (length $P_k$, from $t_{k,0}$ to $t_{k,1}$): $\psi(t) \equiv u_{\min}$;
\item Ramp $3k-1$ (width $W_{3k-1}$, from $t_{k,1}$ to $t_{k,2}$): $\psi(t) = u_{\min} + (u_{\max} - u_{\min})\,\eta_0\bigl(\frac{t - t_{k,1}}{W_{3k-1}}\bigr)$;
\item Extreme-max plateau $I_k^+$ (length $P_k$, from $t_{k,2}$ to $t_{k,3}$): $\psi(t) \equiv u_{\max}$;
\item Ramp $3k$ (width $W_{3k}$, from $t_{k,3}$ to $T_k'$): $\psi(t) = u_{\max} + (v_k - u_{\max})\,\eta_0\bigl(\frac{t - t_{k,3}}{W_{3k}}\bigr)$;
\item Main plateau $I_k^{\mathrm{main}} = [T_k', T_k]$ (length $L_k$): $\psi(t) \equiv v_k$.
\end{enumerate}

Because all derivatives of $\eta_0$ vanish at $0$ and $1$, $\phi \in C^\infty(\R)$ is odd, strictly increasing, and satisfies $u_{\min} \le \phi' \le u_{\max}$.
On each ramp $j \ge 1$ (and its even reflection on $t < 0$) of width $W_j = C_0 2^j \ge 2 C_0$, the slope jump has modulus at most $\Delta$, so $|\phi^{(r)}(t)| \le \Delta M_{r-1} W_j^{-(r-1)}$ for all $r \ge 2$, while $\phi^{(r)} \equiv 0$ on every plateau; this proves~(1).
Taking $R_j := T_{2j}' + \frac{1}{2} L_{2j}$ (the midpoint of $I_{2j}^{\mathrm{main}}$, where $\psi \equiv v_+$) yields~(2).
Summing over both $\pm$ reflections of all ramps $j \ge 1$ gives
\[
\int_{\R} |\phi'''(t)|\,dt \le 2 \sum_{j=1}^\infty W_j \cdot \frac{\Delta M_2}{W_j^2} = \frac{2\Delta M_2}{C_0} \sum_{j=1}^\infty 2^{-j} = \frac{2\Delta M_2}{C_0},
\qquad
\int_{\R} (\phi''(t))^2\,dt \le \frac{2\Delta^2 M_1^2}{C_0},
\]
proving~(3).

For~(4), the Mean Value Theorem gives $\lambda_{n+1} - \lambda_n \in [u_{\min}, u_{\max}]$.
Since $u_{\min} \le \phi' \le u_{\max}$, every interval $[x, x+R)$ has preimage $\phi^{-1}([x, x+R))$ of length in $[D^- R, D^+ R]$, so $D^- R - 1 \le \#(\Lambda_0 \cap [x, x+R)) \le D^+ R + 1$, giving $\ABeur(\Lambda_0) \subseteq [D^-, D^+]$.
Conversely, for any $D \in [D^-, D^+]$ and $k \ge 1$, set $\ell_k := \frac{1}{2} u_{\min} P_k \to \infty$, $a_k := \phi(t_{k,0})$, and $b_k := \phi(t_{k,2})$.
Then $[a_k, a_k + \ell_k) \subset \phi(I_k^-)$ (where $\phi' \equiv u_{\min} = 1/D^+$) gives $\#(\Lambda_0 \cap [a_k, a_k + \ell_k))/\ell_k \ge D^+ - 1/\ell_k$, while $[b_k, b_k + \ell_k) \subset \phi(I_k^+)$ (where $\phi' \equiv u_{\max} = 1/D^-$) gives $\#(\Lambda_0 \cap [b_k, b_k + \ell_k))/\ell_k \le D^- + 1/\ell_k$.
As $x$ varies continuously from $a_k$ to $b_k$, the integer count $N_k(x) := \#(\Lambda_0 \cap [x, x+\ell_k))$ jumps by at most $\pm 1$, so some $x_k \in [a_k, b_k]$ satisfies $|N_k(x_k)/\ell_k - D| \le 1/\ell_k \to 0$.
Hence $\ABeur(\Lambda_0) = [D^-, D^+]$.

For symmetric intervals, oddness of $\phi$ gives $\#(\Lambda_0 \cap [-\phi(T), \phi(T)]) = 2\lfloor T \rfloor + 1$ for every $T > 0$, so setting $R = \phi(T)$ and $s(T) := \phi(T)/T = \frac{1}{T}\int_0^T \psi(\tau)\,d\tau$ yields $\#(\Lambda_0 \cap [-R, R])/(2R) = 1/s(T) + O(1/T)$.
For every $k \ge 1$, $L_k \ge (k+1)^2 T_k'$ implies $T_k'/T_k < (k+1)^{-2}$, so $|s(T_k) - v_k| \le \Delta/(k+1)^2$.
For $k \ge 2$ and $T \in [T_{k-1}, T_k']$, $T_{k-1} > L_{k-1} \ge k^2 E_k$ gives $(T - T_{k-1})/T < k^{-2}$, whence $|s(T) - s(T_{k-1})| \le \Delta/k^2$ and $|s(T) - v_{k-1}| \le 2\Delta/k^2$.
For $T \in [T_k', T_k]$, $\psi \equiv v_k$ makes $s(T) = \frac{T_k'}{T} s(T_k') + (1 - \frac{T_k'}{T}) v_k$ a convex combination of $s(T_k')$ and $v_k$, so $\dist(s(T), [v_-, v_+]) \le 2\Delta/k^2 \to 0$.
Since $s(T_{2j-1}) \to v_-$, $s(T_{2j}) \to v_+$, and $s$ is continuous, the cluster set of $s(T)$ as $T \to \infty$ is precisely $[v_-, v_+]$, yielding $\Asym(\Lambda_0) = [1/v_+, 1/v_-] = [d_-, d_+]$.

Finally, if $\|\alpha\|_\infty \le \delta < \frac{1}{4D^+}$, consecutive gaps of $\Lambda = \{\lambda_n + \alpha_n\}$ lie in $[u_{\min} - 2\delta, u_{\max} + 2\delta] \subset [\frac{1}{2D^+}, \frac{1}{D^-} + \frac{1}{2D^+}]$.
Around each endpoint of any interval $I \subset \R$, the boundary strip of width $2\delta < \frac{1}{2D^+} < u_{\min}$ contains at most~$1$ point of $\Lambda_0$, so $|\#(\Lambda \cap I) - \#(\Lambda_0 \cap I)| \le 2$.
Dividing by $|I| \to \infty$ preserves both $\ABeur$ and $\Asym$ identically.\nobreak\hfill$\square$

\subsection{\texorpdfstring{Proof of Lemma~\ref{lem:block-extraction} and sine-quotient bounds~\eqref{eq:Ftilde-lower}--\eqref{eq:Ftilde-upper}}{Proof of Lemma 3.2 and sine-quotient bounds}}\label{app:block-sine}

\emph{Proof of Lemma~\ref{lem:block-extraction}.}
Set $\delta := \min(\frac{\varepsilon}{8C}, \frac{\alpha}{2}) > 0$.
By definition of $D^-(\Lambda) = \alpha$, choose $r_0 = r_0(\delta) \ge 1$ such that $\#(\Lambda \cap [x, x+r)) \ge (\alpha - \delta) r$ for all $x \in \R$ and all $r \ge r_0$.
Set
\[
L := \left\lceil \max\!\left(L_{\min},\; \frac{4\alpha}{\varepsilon} r_0,\; \frac{2}{\alpha},\; \frac{1}{\varepsilon},\; \frac{1}{D},\; r_0\right) \right\rceil,
\qquad W := C L.
\]
Every interval $S$ of length $L \ge r_0$ automatically satisfies $\#(\Lambda \cap S) \ge (\alpha - \delta) L \ge \frac{\alpha}{2} L \ge 1$.

Call a block $J = [u, u + W)$ \emph{bad} if some subinterval $S = [s, s + L) \subset J$ has $\#(\Lambda \cap S) > (\alpha + \varepsilon) L$.
Write $J \setminus S = A \cup B$ with $A = [u, s)$ and $B = [s+L, u+W)$ ($|A| + |B| = W - L$).
Whether $|A| \ge r_0$ or $|A| < r_0$, we have $\#(\Lambda \cap A) \ge (\alpha - \delta)|A| - \alpha r_0$, and identically for $B$.
Adding the three disjoint pieces and using $2\alpha r_0 \le \frac{\varepsilon}{2} L$ gives, for every bad block $J$,
\[
\#(\Lambda \cap J) > (\alpha + \varepsilon) L + (\alpha - \delta)(W - L) - 2\alpha r_0 \ge (\alpha - \delta) W + \frac{\varepsilon}{2} L,
\]
whereas every good block $J$ still satisfies $\#(\Lambda \cap J) \ge (\alpha - \delta) W$.

By definition of $D^-(\Lambda) = \alpha$, pick an interval $I' = [x_0, x_0 + R')$ with $R' \ge \bigl(\frac{32 C M}{\varepsilon} + 2\bigr) W$ and $\#(\Lambda \cap I') \le (\alpha + \frac{\varepsilon}{16 C}) R'$.
Setting $N := \lfloor R'/W \rfloor$, we have $N \ge \max\bigl(2, \frac{32 C M}{\varepsilon} + 1\bigr) \ge \frac{16 C \alpha}{\varepsilon} + 1$ (since $R'/W \ge \frac{32 C M}{\varepsilon} + 2 > 2$ implies $N \ge 2$ by integrality and $\alpha \le M$).
Trimming to $I := [x_0, x_0 + NW) \subseteq I'$ loses length $< W$ and gives $\#(\Lambda \cap I) \le (\alpha + \frac{\varepsilon}{16 C})(NW + W) \le (\alpha + \frac{\varepsilon}{8C}) NW$.
Partitioning $I$ into $N$ disjoint blocks $J_1, \dots, J_N$ of length $W$ with $N_{\mathrm{bad}}$ bad blocks among them yields
\[
\left(\alpha + \frac{\varepsilon}{8C}\right) NW \ge \#(\Lambda \cap I) \ge N(\alpha - \delta) W + N_{\mathrm{bad}} \cdot \frac{\varepsilon}{2} L.
\]
Since $\delta \le \frac{\varepsilon}{8C}$ and $W = CL$, we obtain $N_{\mathrm{bad}} \cdot \frac{\varepsilon}{2} L \le \frac{\varepsilon}{4C} N(CL) = \frac{\varepsilon}{4} N L$, so $N_{\mathrm{bad}} \le N/2 < N$.
Hence at least one block $J_0 = J_i$ is good.\nobreak\hfill$\square$

\medskip
\emph{Verification of~\eqref{eq:Ftilde-lower} (lower bound at $0$).}
On $B_0^+$, bounded density implies $\lambda_j \ge \lfloor (j-1)/M \rfloor \ge \frac{j}{2M}$ for every $j \ge 2M$ (writing $j - 1 = qM + r$ with $q \ge 1$ gives $j \le (q+1)M \le 2qM$), hence $\lambda_j / \iota(\lambda_j) \ge \frac{D}{2M}$, while for $1 \le j < 2M$ we have $\lambda_j/\iota(\lambda_j) \ge \frac{\eta_0 D}{2M}$; identically on $B_0^-$.
Setting $\kappa_0 := \min(1, \frac{\eta_0 D}{2M})$ and $\kappa_1 := \min(1, \frac{D}{2M})$ gives $\prod_{\lambda \in B_0^+ \cup B_0^-} \frac{\lambda}{\iota(\lambda)} \ge \kappa_0^{4M} \kappa_1^{2(\alpha+\varepsilon)L}$.
On $B_m$ ($1 \le m \le C_1 - 1$), $|\lambda| \ge mL$ and $|\iota(\lambda)| \le (m+1)L$ give $\frac{\lambda}{\iota(\lambda)} \ge \frac{m}{m+1}$; symmetrically on $B_m$ ($-C_1 \le m \le -2$), putting $k := |m| - 1 \in \{1, \dots, C_1 - 1\}$ gives $\frac{\lambda}{\iota(\lambda)} \ge \frac{k}{k+1}$.
Since each block contains at most $(\alpha + \varepsilon) L$ points and $\prod_{m=1}^{C_1-1} \frac{m}{m+1} = C_1^{-1}$ telescopes on both sides, multiplying over all blocks yields~\eqref{eq:Ftilde-lower} with $A_1 := 2(\alpha + \varepsilon)\log(1/\kappa_1)$.

\medskip
\emph{Verification of~\eqref{eq:Ftilde-upper} (uniform upper bound for $|x| \ge C_1 L$).}
By symmetry, consider $x \ge C_1 L$ (for $x \le -C_1 L$, the endpoint $x = -C_1 L$ may coincide with $\iota(\lambda_*)$, a removable singularity handled continuously by $0 \le |x - \iota(\lambda_*)| < \frac{1}{2D}$).
\begin{itemize}
\item \emph{Closest point:} There is at most one $\lambda_* \in \Lambda_*$ with $0 \le |x - \iota(\lambda_*)| < \frac{1}{2D}$; pairing it with $\sin(\pi D x)$ (using $|\sin(\pi D x)| = |\sin(\pi D(x - \iota(\lambda_*)))| \le \pi D |x - \iota(\lambda_*)|$) gives $\bigl|\frac{\sin(\pi D x)}{\pi D x} \cdot \frac{x - \lambda_*}{x - \iota(\lambda_*)}\bigr| \le \frac{|x - \lambda_*|}{|x|} \le \frac{\frac{1}{2D} + L}{C_1 L} \le 1$ (since $L \ge 1/D, C_1 \ge 6$). If no such $\lambda_*$ exists, use $|\frac{\sin(\pi D x)}{\pi D x}| \le 1$.
\item \emph{Near points ($|x - \iota(\lambda)| \le 2L$, $\lambda \neq \lambda_*$):} All $\iota(\lambda) \in \Gamma_0 \cap [-C_1 L, C_1 L)$ lie on one side of $x$ at distinct lattice points at distances $d_k \ge \frac{1}{2D} + \frac{k-1}{D} \ge \frac{k}{2D}$ (so $d_k \le 2L$ forces $k \le \lfloor 2DL + \frac{1}{2}\rfloor \le K := \lceil 2DL \rceil$), whence with $|\lambda - \iota(\lambda)| \le L$,
\[
\prod_{\text{near }\lambda} \frac{|x - \lambda|}{|x - \iota(\lambda)|}
\le \prod_{k=1}^K \left(1 + \frac{2DL}{k}\right)
\le \binom{2K}{K}
\le 4^{2DL + 1}.
\]
\item \emph{Far points ($|x - \iota(\lambda)| > 2L$):} Since $\iota(\Lambda_*) \subset [-C_1 L, C_1 L)$ has diameter $2C_1 L$, the integers $j = \lfloor |x - \iota(\lambda)|/L \rfloor \ge 2$ take at most $2C_1 + 1$ distinct values $2 \le j_1 < \dots < j_t$ ($j_r \ge r+1$).
Each band $|x - \iota(\lambda)| \in [j_r L, (j_r + 1)L)$ lies in an interval of length $L$, meeting at most two blocks $B_m$ (or $B_0^\pm$), and since $\iota$ maps each block into itself, containing at most $2(\alpha + \varepsilon) L$ points of $\Lambda_*$:
\[
\prod_{\text{far }\lambda} \frac{|x - \lambda|}{|x - \iota(\lambda)|}
\le \prod_{r=1}^{2C_1+1} \left(1 + \frac{1}{r+1}\right)^{2(\alpha+\varepsilon)L}
= \left(\frac{2C_1 + 3}{2}\right)^{2(\alpha+\varepsilon)L}
\le (2C_1 + 1)^{2(\alpha+\varepsilon)L}.
\]
\end{itemize}
Multiplying the three factors yields~\eqref{eq:Ftilde-upper} with $A_2 := 2D\log 4$.\nobreak\hfill$\square$

\subsection{\texorpdfstring{Sliding and centered Euclidean-ball density spectra in Theorem~\ref{thm:4}(1)}{Sliding and centered Euclidean-ball density spectra in Theorem 4(1)}}\label{app:ball-slabs}
Writing $x = (x_1, x') \in \R \times \R^{d-1}$, for sliding balls $B(x, R)$, slicing along $\R \times \{m\}$ ($m \in \Z^{d-1}, |m - x'| < R$) produces chords of length $c_m := 2\sqrt{R^2 - |m - x'|^2}$, each containing between $D^- c_m - 3$ and $D^+ c_m + 3$ points of $\Lambda_1$ (by Lemma~\ref{lem:diffeo}(4)), with $\sum_{|m - x'| < R} c_m = \omega_d R^d + O(R^{d-1})$; thus $\ABeur^{\mathrm{ball}}(\Lambda_{\mathrm{prod}}) \subseteq [D^-, D^+]$.
Placing balls of radius $R_k = \frac{1}{4} u_{\min} P_k$ inside $\phi(I_k^\pm) \times \R^{d-1}$ and sliding continuously (each sphere $\partial B(x, R_k)$ lies inside the unit shell $R_k - 1 < |y - x| < R_k + 1$ of volume $O(R_k^{d-1})$, meeting at most $O(R_k^{d-1})$ points by bounded density, so normalized jumps have size $O(R_k^{-1}) \to 0$) yields $\ABeur^{\mathrm{ball}}(\Lambda_{\mathrm{prod}}) = [D^-, D^+]$.

For centered balls $B(0, R)$ with $R = \phi(T) \in [\phi(T_{k-1}), \phi(T_k)]$ ($k \ge 2$, taken large enough that $R > \sqrt{d}/2$), note first that for every $0 \le h \le R$, replacing each fiber chord of $U_h := B(0, R) \cap \{|x_1| \le h\}$ by the unit cross-section prism around $m \in \Z^{d-1}$ sandwiches the chord-length sum between $\Vol_d(B(0, R - \frac{\sqrt{d}}{2}) \cap \{|x_1| \le h\})$ and $\Vol_d(B(0, R + \frac{\sqrt{d}}{2}) \cap \{|x_1| \le h\})$, yielding $\sum_{|m| < R} \operatorname{len}(U_h \cap (\R \times \{m\})) = \Vol_d(U_h) + O_d(R^{d-1})$ uniformly in $h$ (and hence identically for any difference slab $\{h_1 < |x_1| \le h_2\}$).
Partition $B(0, R)$ according to $|x_1|$ into four slabs $S_1, S_2, S_3, S_4$:
\begin{itemize}
\item $S_1 = B(0, R) \cap \{|x_1| \le \phi(T_{k-1}')\}$: since $T_{k-1} > L_{k-1} \ge k^2 T_{k-1}'$, we have $\phi(T_{k-1}') \le \frac{u_{\max}}{u_{\min} k^2} R$, so $\Vol_d(S_1) = O(k^{-2} R^d)$ and summing $O(1)$ points per unit length along the $O(R^{d-1})$ fibers gives $\#(\Lambda_{\mathrm{prod}} \cap S_1) = O(k^{-2} R^d + R^{d-1})$;
\item $S_2 = B(0, R) \cap \{\phi(T_{k-1}) < |x_1| \le \phi(T_k')\}$ (when $R > \phi(T_{k-1})$): since $T_{k-1} > k^2 E_k$, this excursion slab has width at most $u_{\max} E_k \le \frac{u_{\max}}{u_{\min} k^2} R$, hence $\Vol_d(S_2) = O(k^{-2} R^d)$ and $\#(\Lambda_{\mathrm{prod}} \cap S_2) = O(k^{-2} R^d + R^{d-1})$;
\item $S_3 = B(0, R) \cap \{\phi(T_{k-1}') < |x_1| \le \phi(T_{k-1})\}$ (where $\phi' \equiv v_{k-1}$): summing over $O(R^{d-1})$ lattice fibers yields $\frac{1}{v_{k-1}}\Vol_d(S_3) + O(R^{d-1})$ points;
\item $S_4 = B(0, R) \cap \{\phi(T_k') < |x_1| < R\}$ (where $\phi' \equiv v_k$, when $R > \phi(T_k')$): yields $\frac{1}{v_k}\Vol_d(S_4) + O(R^{d-1})$ points.
\end{itemize}
Dividing by $\omega_d R^d$ expresses $\#(\Lambda_{\mathrm{prod}} \cap B(0, R))/(\omega_d R^d)$ as a convex combination of $1/v_{k-1}$ and $1/v_k$ up to $O(k^{-2} + R^{-1})$ (with $R^{-1} = O(k^{-2})$ since $R \ge u_{\min} L_{k-1} \gg k^2$), attaining $d_+ + O(k^{-2})$ at $R = \phi(T_{2j-1})$ and $d_- + O(k^{-2})$ at $R = \phi(T_{2j})$.
As $R$ varies continuously, points on $\partial B(0, R)$ lie in the shell $R - 1 < |y| < R + 1$ of volume $O(R^{d-1})$, holding $O(R^{d-1})$ points by bounded density; dividing by $\omega_d R^d$ bounds jump discontinuities by $O(R^{-1}) \to 0$, confirming $\Asym^{\mathrm{ball}}(\Lambda_{\mathrm{prod}}) = [d_-, d_+]$.\nobreak\hfill$\square$

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.


\begin{thebibliography}{99}

\bibitem{Bjo26}
M.~Bj\"orklund,
\emph{Stealthy point processes and lattice induction},
preprint, \url{https://arxiv.org/abs/2607.25616} (2026).

\bibitem{Bor26}
K.~Boruszewski,
\emph{Level-zero tilings by translates: relative-density rigidity, gap thresholds, unbounded ratios, and radial non-uniformity},
preprint, \url{https://doi.org/10.5281/zenodo.24788182} (December~3, 2026).

\bibitem{Gar07}
J.~B.~Garnett,
\emph{Bounded Analytic Functions},
rev.\ 1st ed., Graduate Texts in Mathematics \textbf{236}, Springer, New York, 2007.

\bibitem{HJ94}
V.~Havin and B.~J\"oricke,
\emph{The Uncertainty Principle in Harmonic Analysis},
Ergebnisse der Mathematik und ihrer Grenzgebiete (3) \textbf{28}, Springer-Verlag, Berlin, 1994.

\bibitem{KL96}
M.~N.~Kolountzakis and J.~C.~Lagarias,
\emph{Structure of tilings of the line by a function},
Duke Math.\ J.\ \textbf{82} (1996), no.~3, 653--678.

\bibitem{KL21}
M.~N.~Kolountzakis and N.~Lev,
\emph{Tiling by translates of a function: results and open problems},
Discrete Analysis \textbf{2021:12} (2021), 24~pp.,
\url{https://doi.org/10.19086/da.28122} (arXiv:2009.09410).

\bibitem{Lan67}
H.~J.~Landau,
\emph{Necessary density conditions for sampling and interpolation of certain entire functions},
Acta Math.\ \textbf{117} (1967), 37--52.

\bibitem{LM91}
H.~Leptin and D.~M\"uller,
\emph{Uniform partitions of unity on locally compact groups},
Adv.\ Math.\ \textbf{90} (1991), no.~1, 1--14.

\bibitem{Lev22}
N.~Lev,
\emph{An example concerning Fourier analytic criteria for translational tiling},
Rev.\ Mat.\ Iberoam.\ \textbf{38} (2022), no.~6, 1975--1991.

\bibitem{OU16}
A.~M.~Olevskii and A.~Ulanovskii,
\emph{Functions with Disconnected Spectrum: Sampling, Interpolation, Translates},
University Lecture Series \textbf{65}, American Mathematical Society, Providence, RI, 2016.

\bibitem{Tse26}
A.~Tselishchev,
\emph{A new example of crystalline-type measure with unit masses and an application to tiling of the real line by translates of a function},
preprint, \url{https://arxiv.org/abs/2608.09354} (2026).

\end{thebibliography}
\end{document}